\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.08in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{amssymb,mathtools,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Polynomial bounds for critical sets of solutions
  to elliptic equations with Lipschitz coefficients}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\setlist[enumerate]{leftmargin=2.15em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]

\title[Critical sets of elliptic equations]{Polynomial bounds for critical sets of solutions\\
to elliptic equations with Lipschitz coefficients}

\begin{document}

\begin{abstract}
We study the critical set of a nonconstant solution of a real, uniformly
elliptic divergence-form equation in \(\mathbb R^d\) with Lipschitz
coefficients. We bound its local Hausdorff measure of dimension \(d-2\)
and the corresponding upper Minkowski content by a polynomial in the logarithmic growth
of the gradient. The exponent depends only on the dimension and equals
one in the plane. In higher dimensions the proof combines a packing
estimate for points of nearly maximal frequency with a quantitative
frequency reduction away from those points.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let \(B_r(x)=B(x,r)\) denote the open Euclidean ball of radius \(r\)
centered at \(x\), and write \(B_r=B_r(0)\). Let \(A\) be a real Lipschitz
matrix field on \(B_2\subset\mathbb R^d\), \(d\ge2\), with
\[
 \lambda I\le \tfrac12(A+A^t)\le\lambda^{-1}I,\qquad 0<\lambda\le1.
\]
Let \(u\in W^{1,2}_{\mathrm{loc}}(B_2)\) be a nonconstant real weak solution of
\begin{equation}\label{eq:pde}
 \operatorname{div}(A\nabla u)=0\qquad\text{in }B_2.
\end{equation}
Define the critical set and the logarithmic growth of the gradient by
\[
 \mathcal C(u)=\{x\in B_2:\nabla u(x)=0\},\qquad
 \mathcal N=1+\log\frac{\sup_{B_{3/2}}|\nabla u|}
                          {\sup_{B_1}|\nabla u|}.
\]
We abbreviate \(\mathcal C(u)\) to \(\mathcal C\) and denote the open
\(t\)-neighborhood of a set \(E\) by
\(T_t(E)=\{y\in\mathbb R^d:\operatorname{dist}(y,E)<t\}\).

\begin{theorem}\label{thm:main}
There are constants \(p=p(d)<\infty\) and
\(C=C(d,\lambda,\operatorname{Lip} A)\) such that
\begin{align}
 \mathcal H^{d-2}(\mathcal C\cap B_1)&\le C\mathcal N^p,
                       \label{eq:measure}\\
 |T_t(\mathcal C\cap B_1)|&\le C\mathcal N^p t^2
                  \qquad (0<t\le1). \label{eq:tube}
\end{align}
In dimension two one may take \(p=1\).
\end{theorem}

On \(B_{2r}(x)\) one uses the gradient suprema on \(B_{3r/2}(x)\)
and \(B_r(x)\). Both right-hand sides acquire the factor \(r^{d-2}\),
the range in \eqref{eq:tube} becomes \(0<t\le r\), and the coefficient
bound is \(r\operatorname{Lip} A\). Corollary~\ref{cor:one} gives a
formulation in terms of the frequency at a single point.

The planar exponent is sharp. Take a holomorphic function with derivative
\(\prod_{j=1}^m(z-a_j)\), where the \(a_j\) are distinct points of
\(B_{1/4}\), and let \(u\) be its real part. Then \(\mathcal N=O(m)\)
and \(u\) has \(m\) critical points. In dimensions \(d\ge3\) consider
the harmonic functions
\[
 u_m(x)=e^{\sqrt2 m x_3}\cos(mx_1)\cos(mx_2).
\]
Here \(\mathcal N\asymp m\). The simultaneous zeros of the two cosines
give at least \(c m^2\) disjoint critical \((d-2)\)-disks of fixed radius
in \(B_1\). Thus \(p\ge2\) in these dimensions. We do not optimize the
exponent for \(d\ge3\).

\subsection{Structure of the proof}
Write \(k=d-2\). In higher dimensions we estimate the number \(n_t(E)\)
of balls of radius \(t\) needed to cover a set of critical points \(E\).
Section~\ref{sec:frequency} reduces the problem to a local estimate under
an upper bound \(N\) for a monotone frequency. The induction on \(N\)
requires two estimates at the exponent \(k\).

First consider centers at which the frequency stays within a fixed
small fraction of \(N\) down to a radius assigned to each center.
For \(u=\operatorname{Re}((x_1+i x_2)^m)\), \(m\ge2\), every point of
the critical \(k\)-plane has frequency \(m\) at every scale. Hence there
can be order \(t^{-k}\) such centers separated by \(t\) in a unit ball.
Proposition~\ref{prop:packing} gives a uniform bound for the sum of the
\(k\)-th powers of the radii of disjoint balls, including families with
many different radii.

The main analytic issue in this estimate is the choice of scale.
If the centers deviate from a \(k\)-plane by a fraction \(a\) of a
radius \(s\), one compares heights on translated annuli of radius
comparable to \(s/a\) when \(Na^2\) is large. For smaller deviations
one works at radius comparable to \(\sqrt N\,s\) and uses the parity
of a spherical harmonic. The summation in \eqref{eq:E11} controls the
squared deviations even though the testing radius depends on \(a\).
The geometric construction also estimates the scales at which a disk
in the approximating plane contains a hole of fixed relative size.

The second estimate concerns the complement of the selected balls.
Subdivision by distance to a \(k\)-plane can cost a fixed amount of
\(k\)-content at every dyadic scale. To sum these costs, we obtain a
stronger frequency reduction where the centers fill the approximating
plane sufficiently well. Lemma~\ref{lem:offaxis} uses a Carleman weight
with a logarithmic pole in the variables given by log radius and normal
angle. Proposition~\ref{prop:whitney} combines this reduction with a
bound on the exceptional balls. For the resulting pieces of radii \(R_j'\)
and frequency bounds \(N_j'\), the sum
\[
 \sum_j (R_j')^k\left(\frac{1+N_j'}{1+N}\right)^{p_0}
\]
can be made arbitrarily small by choosing \(p_0\) large in terms of \(d\).
This gives the induction in Section~\ref{sec:induction} at each prescribed
covering radius \(t\).

\section{Frequency and normalization}\label{sec:frequency}

Set \(B=(A+A^t)/2\) and \(b_j=\sum_i\partial_i(A-B)_{ij}\). We use
\(L\) for an upper bound on \(\operatorname{Lip} B+\|b\|_\infty\).
By skew symmetry, \eqref{eq:pde} becomes
\begin{equation}\label{eq:drift}
 \operatorname{div}(B\nabla u)+b\cdot\nabla u=0.
\end{equation}
In particular all estimates below depend on the skew part only through
\(b\). Interior difference quotients give \(u\in W^{2,2}_{\mathrm{loc}}\).
In nondivergence form the right-hand side is bounded by \(CL|\nabla u|\).
Interior \(W^{2,q}\) estimates and Sobolev iteration therefore give
\(u\in W^{2,q}_{\mathrm{loc}}\) for every \(1<q<\infty\) and
\(u\in C^{1,\alpha}_{\mathrm{loc}}\) for \(0<\alpha<1\).
In this section constants depend on \(d,\lambda\) unless stated otherwise.

\subsection{Height and frequency}
For a center \(x\) put
\[
 E_x(r)=x+B(x)^{1/2}B_r,\qquad
 d_x(X)=|B(x)^{-1/2}(X-x)|.
\]
In the coordinates \(X=x+B(x)^{1/2}y\), the function
\(v(y)=u(X)-u(x)\) satisfies \eqref{eq:drift} with coefficients
\[
 a(y)=B(x)^{-1/2}B(X)B(x)^{-1/2},\qquad
 c(y)=B(x)^{-1/2}b(X).
\]
Thus \(a(0)=I_d\), \(|a(y)-I_d|\le CL|y|\), and
\(|Da|+|c|\le CL\) almost everywhere. For \(\nu=y/|y|\) and
\(\mu=a\nu\cdot\nu\), set
\begin{align*}
 H(r)&=\int_{\partial B_r}\mu v^2,
 &D(r)&=\int_{B_r}a\nabla v\cdot\nabla v,\\
 I(r)&=\int_{\partial B_r}v\,a\nabla v\cdot\nu
       =D(r)-\int_{B_r}v\,c\cdot\nabla v,
 &J(r)&=\int_{\partial B_r}\frac{(a\nabla v\cdot\nu)^2}{\mu}.
\end{align*}
The normalized height, frequency and corrected frequency are
\begin{equation}\label{eq:F1}
 K_x(r)=(r^{1-d}H(r))^{1/2},\quad F_x(r)=\frac{rI(r)}{H(r)},\quad
 \widehat F_x(r)=e^{C_*Lr}(F_x(r)+1).
\end{equation}

\begin{lemma}\label{lem:monotone}
There are \(c_*>0\) and \(C_*>0\), depending only on \(d,\lambda\),
such that on the range \(E_x(r)\Subset B_2\), \(Lr\le c_*\),
one has \(H(r)>0\), \(\widehat F_x(r)\ge1\), and
\begin{equation}\label{eq:F2}
 \widehat F_x'(r)\ge0,\qquad F_x(r)\ge-CLr,\qquad
 \frac{d}{dr}\log K_x(r)=\frac{F_x(r)}r+O(L).
\end{equation}
The differentiated quantities are locally absolutely continuous at
positive radii and the derivative assertions hold almost everywhere.
Moreover,
\begin{equation}\label{eq:F3}
 \left|\frac{rD(r)}{H(r)}-F_x(r)\right|\le CLr(F_x(r)+1).
\end{equation}
\end{lemma}

\begin{proof}
Work first on an interval where \(H>0\). The trace Poincaré inequality
gives \(\int_{B_r}v^2\le C(r^2D+rH)\). Hence
\[
 |D-I|\le CL(rD+H),\qquad rD/H\le C(F_x+1),\qquad F_x\ge-CLr,
\]
by taking \(c_*\) small. This also proves \eqref{eq:F3}.
Differentiating \(H\) and integrating by parts on the sphere gives
\[
 H'=(d-1)H/r+2I+O(LH),
\]
since the spherical divergence of \(a\nu-\mu\nu\) is \(O(L)\).
This yields the height identity.

For the energy, integrate the divergence of
\[
 (a\nabla v\cdot\nabla v)Z-2(Z\cdot\nabla v)a\nabla v,\qquad Z=ay/\mu .
\]
Since \(DZ=I_d+O(L|y|)\), the second derivatives of \(v\) cancel
after using the equation, leaving
\((d-2)a\nabla v\cdot\nabla v+O(L|y|\,|\nabla v|^2)\).
The boundary integral is \(rD'-2rJ\). Consequently
\[
 D'=(d-2)D/r+2J+O(LD).
\]
The integral formulas and local Sobolev regularity justify these
differentiations for almost every radius and give the asserted absolute
continuity. Put \(V=J-I^2/H\ge0\). The drift term satisfies
\[
 |I'-D'|\le CL\sqrt{HD'}
 \le CL\big(\sqrt{HD/r}+|I|+\sqrt{HV}\big).
\]
In differentiating \(rI/H\), the principal terms give \(2rV/H\).
The contribution from replacing \(D\) by \(I\) in \((d-2)D/r\)
is bounded by \(CL(F_x+1)\) after multiplication by \(r/H\).
The remaining errors are bounded by
\(CL(F_x+1)+CLr\sqrt{V/H}\). Young's inequality and \(F_x+1\ge1/2\)
give
\[
 F'_x(r)\ge rV/H-CL(F_x(r)+1).
\]
Taking \(C_*\) sufficiently large yields \eqref{eq:F2} and
\(\widehat F_x\ge1\).

If \(H(r)=0\), testing with \(v\) and absorbing the drift by Poincaré's
inequality shows that \(v=0\) on \(B_r\). Conversely, on any component
of \(\{H>0\}\), monotonicity bounds \(F_x\) above to the left of any
fixed interior radius. Integration of the height identity rules out a
positive left endpoint of the component. Thus constancy near a point
implies constancy on all its admissible ellipsoids. The radii of these
ellipsoids are locally bounded below on compact subsets of the domain
when chosen maximal up to a fixed factor. Propagation across the relative
boundary of any open set of constancy gives constancy throughout the
connected domain, contrary to the hypothesis.
\end{proof}

For \(0<m\le1/2\), the height controls both the oscillation and the
gradient in a smaller ellipsoid,
\begin{equation}\label{eq:F4}
 \sup_{E_x((1-m)r)}\big(|u-u(x)|+mr|\nabla u|\big)
 \le C m^{-d/2}K_x(r).
\end{equation}
Indeed, \eqref{eq:F2} implies \(K_x(t)\le e^{CLr}K_x(r)\) for
\(0<t\le r\), whence \(\int_{B_r}v^2\le Cr^dK_x(r)^2\).
Apply the interior \(L^2\)-to-\(C^1\) estimate on balls of radius
comparable to \(mr\) in the normalized coordinates.

\subsection{From gradient growth to frequency}

\begin{lemma}[Uniform frequency bound]\label{lem:local}
There is \(r_1=r_1(d,\lambda,L)>0\) such that
\begin{equation}\label{eq:F5}
 \sup_{x\in B_{9/8},\ 0<r\le r_1}\widehat F_x(r)
 \le C(d,\lambda,L)\mathcal N.
\end{equation}
\end{lemma}

\begin{proof}
Normalize \(\sup_{B_{3/2}}|\nabla u|=1\).
Set \(S(x,t)=\sup_{B_t(x)}|\nabla u|\) and \(M=\lambda^{-1/2}\).
Choose \(\sigma=\sigma(d,\lambda,L)>0\) with
\(8M^2\sigma<1/4\) and \(8ML\sigma<c_*\). For \(x\in B_{9/8}\) put
\[
 r_0=\sigma/(2M),\qquad r_1=4M\sigma,\qquad r_2=8M\sigma.
\]
All three ellipsoids are contained in \(B_{3/2}\). The inclusions
\(B_{t/M}(x)\subset E_x(t)\subset B_{Mt}(x)\), estimate \eqref{eq:F4},
and integration along segments give
\[
 K_x(r_0)\le C\sigma S(x,\sigma),\qquad
 K_x(r_1)\ge c\sigma S(x,2\sigma),\qquad
 K_x(r_2)\le C\sigma.
\]
By \eqref{eq:F2}, the derivative of \(\log(rK_x(r))\) with respect
to \(\log r\) is \(e^{-C_*Lr}\widehat F_x(r)+O(Lr)\).
The increment on \([r_0,r_1]\) is at most \(C\widehat F_x(r_1)+C\),
and that on \([r_1,r_2]\) is at least \(c\widehat F_x(r_1)-C\).
Combining the inequalities yields
\[
 S(x,\sigma)\ge c\,S(x,2\sigma)^C,\qquad
 \widehat F_x(r_1)\le C\big(1+\log(1/S(x,2\sigma))\big).
\]
There is \(x_0\in B_1\) with \(S(x_0,\sigma)\ge\tfrac12e^{1-\mathcal N}\).
Join \(x_0\) to \(x\) by a chain along the line segment with steps of
length at most \(\sigma\). Each \(\sigma\)-ball is contained in the next
\(2\sigma\)-ball. Iteration for at most \(C/\sigma\) steps gives
\(\log(1/S(x,\sigma))\le C(d,\lambda,L)\mathcal N\).
The bound at \(r_1\) and monotonicity now imply \eqref{eq:F5}.
\end{proof}

\subsection{The planar case}

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(d=2\)]
Set \(g=u_{x_1}-i u_{x_2}\). Then
\(\bar\partial g=\Delta u/2\) and
\(\partial g=(u_{11}-u_{22})/2-i u_{12}\). Expanding \eqref{eq:drift}
gives
\[
 (\operatorname{tr} B)\bar\partial g
 =-(B_{11}-B_{22})\Re\partial g+2B_{12}\Im\partial g
 -(\operatorname{div}B+b)\cdot\nabla u.
\]
By dividing the second-order terms by \(\partial g\) and the
first-order term by \(g\), with zero quotients at zero denominators,
we obtain \(\bar\partial g=\mu_0\partial g+\nu_0g\), where
\[
 \|\mu_0\|_\infty\le
 \sup\frac{\sqrt{(B_{11}-B_{22})^2+4B_{12}^2}}{\operatorname{tr}B}
 \le k_\lambda<1,\qquad \|\nu_0\|_\infty\le C_\lambda L.
\]
Extend both coefficients by zero from \(B_{3/2}\).
The Beurling transform \(\mathcal S=\partial\bar\partial^{-1}\) is an
\(L^2\) isometry and bounded on \(L^4\). By interpolation choose
\(q>2\) such that \(k_\lambda\|\mathcal S\|_{L^q\to L^q}<1\).
Let \(w=(I-\mu_0\mathcal S)^{-1}\nu_0\), which is supported in
\(\overline B_{3/2}\), and take its Cauchy transform
\(\phi=\bar\partial^{-1}w\). Then
\[
 \bar\partial\phi-\mu_0\partial\phi=\nu_0,\qquad
 \|\phi\|_\infty\le C_\lambda L,
\]
where the bound follows from Hölder's inequality on the support of \(w\).

Thus \(e^{-\phi}g\) solves the homogeneous Beltrami equation on
\(B_{3/2}\). By the measurable Riemann mapping theorem and Stoilow
factorization \cite{AIM}, we can write
\(e^{-\phi}g=f\circ\chi\), where \(f\) is holomorphic on \(\mathbb D\)
and \(\chi:B_{3/2}\to\mathbb D\) is quasiconformal, fixes zero and has
distortion bounded in terms of \(\lambda\). Here we have composed the
principal map with a conformal map of its image onto \(\mathbb D\).
Compactness of normalized quasiconformal self-maps of the disk gives
\(\chi(B_1)\subset B_{r_\lambda}\) for some \(r_\lambda<1\).

If \(f\) has \(j\) zeros in \(\overline B_{r_\lambda}\), counted with
multiplicity, divide by their finite Blaschke product. The maximum
principle gives
\[
 \sup_{B_{r_\lambda}}|f|
 \le\left(\frac{2r_\lambda}{1+r_\lambda^2}\right)^j
 \sup_{\mathbb D}|f|.
\]
The left side is at least \(e^{-C_\lambda L}\sup_{B_1}|g|\), while
\(\sup_{\mathbb D}|f|\le e^{C_\lambda L}\sup_{B_{3/2}}|g|\).
Taking logarithms yields
\(\#(\mathcal C\cap B_1)\le j\le C(\lambda,L)\mathcal N\).
Covering each point by a disk of radius \(t\) proves \eqref{eq:tube}.
\end{proof}

\subsection{Normalization in higher dimensions}
For the rest of the argument let \(d\ge3\) and \(k=d-2\).
Choose \(N=C(d,\lambda,L)\mathcal N\) with the constant sufficiently
large. We work in coordinate neighborhoods where, in the new variables,
\begin{equation}\label{eq:F6}
 \begin{gathered}
 B(0)=I_d,\qquad \tfrac12 I_d\le B\le 2I_d,\qquad
 L\le\delta_*N^{-40},\\
 \widehat F_y(t)\le N\qquad (y\in B_1,\ 0<t\le1).
 \end{gathered}
\end{equation}
Here \(\delta_*>0\) may be any sufficiently small dimensional constant.
Indeed, fix a large dimensional radius \(R_{\rm ext}\ge10\). At each
\(x\in B_1\) make the change of variables
\begin{equation}\label{eq:patch}
 X=x+\varepsilon B(x)^{1/2}y,\qquad
 \varepsilon=\varepsilon_0N^{-40}.
\end{equation}
The transformed coefficients are \(B(x)^{-1/2}B(X)B(x)^{-1/2}\)
and \(\varepsilon B(x)^{-1/2}b(X)\), so the new coefficient bound is
at most \(C_\lambda\varepsilon L\). Choose \(\varepsilon_0>0\)
depending on \(d,\lambda,L\) and the fixed dimensional parameters so
that the first line of \eqref{eq:F6} holds on \(B_{R_{\rm ext}}\),
its image lies in \(B_{9/8}\), and \(\varepsilon\le r_1\).

The uncorrected frequency at \(y,t\) in the new variables equals
the original one at \(X,\varepsilon t\). Indeed, after removal of
the scale factor \(\varepsilon\), the two normalizing matrices have
the same product with their transposes and hence differ by a right
orthogonal factor. The exponential correction is uniformly bounded.
Lemma~\ref{lem:local} therefore gives the second line of \eqref{eq:F6}.
From this point through the local covering argument all constants can
be chosen in the fixed ellipticity class \([1/2,2]\).

\section{A Carleman estimate on the product cylinder}

We prove a Carleman estimate on the cylinder for use on translated
annuli in the next section. Retaining the integral over the exceptional
angular region allows us to control that region by translating the
center, without differentiating an angular cutoff.

Equip \(\mathbb R\times\mathbb S^{d-1}\) with the product metric
\(g=dt^2+g_{\mathbb S^{d-1}}\). All derivatives and integrals below refer
to \(g\), and \(\Delta=\operatorname{div}\nabla\). We identify symmetric
endomorphisms with symmetric bilinear forms. On an open set \(\Omega\)
consider the operator
\[
 P=\operatorname{div}(a\nabla)+B\cdot\nabla,\qquad
 a=a^*,\quad \|a-I\|_{W^{1,\infty}}\le\eta,\quad \|B\|_\infty\le B_0 .
\]

\begin{lemma}[Carleman estimate with an exceptional set]\label{lem:cylinder}
Let \(G\subset\Omega\) be measurable and let \(\Psi\in C^3(\Omega)\)
satisfy \(\sup_\Omega|\nabla^j\Psi|\le M\) for \(1\le j\le3\), with
\(M\ge1\). Suppose that on \(\Omega\setminus G\),
\begin{equation}\label{eq:C1}
 \Psi_{tt} I+\operatorname{Hess}_{\theta}\Psi\ge I
\end{equation}
as quadratic forms on angular tangent spaces. Set
\[
 \Phi=-t+\kappa\Psi,\qquad v=e^{\tau\Phi}w,\qquad
 Q=|\nabla v|^2+\tau^2|v|^2 .
\]
There are constants \(c,C>0\), depending only on \(d,B_0\), such that if
\begin{equation}\label{eq:C2}
 0<\kappa\le c M^{-4},\qquad \eta\le c\kappa,\qquad \tau\kappa\ge C M^4 ,
\end{equation}
then every compactly supported \(w\in W^{2,2}(\Omega)\) satisfies
\begin{equation}\label{eq:C3}
 \kappa\tau\int_\Omega Q
 \le C\int_\Omega e^{2\tau\Phi}|Pw|^2
       + C M\kappa\tau\int_G Q .
\end{equation}
\end{lemma}

In particular, the weight need only be defined on a neighborhood of
\(\operatorname{supp}w\). We will use this freedom for weights with a pole.

\subsection{Conjugation and the mixed term}

By density it suffices to consider real \(w\in C^\infty_c(\Omega)\).
Write \(e_t=\partial_t\) and set
\[
 X=a\nabla\Phi,\qquad q=a(\nabla\Phi,\nabla\Phi),\qquad
 m=\Delta\Phi,\qquad E=\int_\Omega Q .
\]
With
\[
 Sv=\operatorname{div}(a\nabla v)+\tau^2 qv,\qquad
 Tv=-2\tau X\cdot\nabla v-\tau m v ,
\]
conjugation gives
\begin{equation}\label{eq:CL4}
 \begin{aligned}
 e^{\tau\Phi}P(e^{-\tau\Phi}v)&=Sv+Tv+\mathcal Rv,\\
 \mathcal Rv&=-\tau(\operatorname{div}X-m)v+
                  B\cdot(\nabla v-\tau v\nabla\Phi).
 \end{aligned}
\end{equation}
Using \(m=\Delta\Phi\) in \(T\) avoids second derivatives of \(a\).
Since \(e_t\) is parallel and \(\nabla\Phi=-e_t+\kappa\nabla\Psi\), we have
\begin{equation}\label{eq:CL5}
 \begin{aligned}
 |X+e_t|+|q-1|&\le C_d(\eta+\kappa M),&
 |\operatorname{div}X-m|&\le C_d\eta,\\
 |\nabla X-\kappa\operatorname{Hess}\Psi|&\le C_d\eta,&
 |m|+|\nabla m|&\le C_d\kappa M .
 \end{aligned}
\end{equation}
In particular \(\|\mathcal Rv\|_2^2\le C_d(\eta^2+B_0^2)E\).

Put \(Y=\nabla v\) and use the real \(L^2\) pairing. Integration by parts gives
\begin{equation}\label{eq:CL6}
 \begin{aligned}
 2\langle Sv,Tv\rangle
   &=4\tau\int g(\nabla_{aY}X,Y)
     -2\tau\int(\nabla_X a)(Y,Y)\\
   &\quad+2\tau\int(m-\operatorname{div}X)a(Y,Y)
     +2\tau\int v\,a(Y,\nabla m)\\
   &\quad+2\tau^3\int\bigl[Xq+q(\operatorname{div}X-m)\bigr]v^2 .
 \end{aligned}
\end{equation}
Here and below, integrals without a subscript are over \(\Omega\). The
two identities used in the calculation are
\[
 \begin{aligned}
 2\operatorname{Hess}v(aY,X)&=X(a(Y,Y))-(\nabla_X a)(Y,Y),\\
 Xq&=(\nabla_X a)(\nabla\Phi,\nabla\Phi)
            +2\kappa\operatorname{Hess}\Psi(X,X).
 \end{aligned}
\]
Both follow from the weak product rule for Lipschitz \(a\).
Using \eqref{eq:CL5} in \eqref{eq:CL6} and
\(\int|v||Y|\le E/(2\tau)\), we obtain
\begin{equation}\label{eq:CL7}
 \begin{aligned}
 2\langle Sv,Tv\rangle
 &\ge 4\kappa\tau\int
     \bigl[\operatorname{Hess}\Psi(Y,Y)+\tau^2\Psi_{tt}v^2\bigr]\\
 &\quad-C_d\tau(\eta+\kappa^2 M^2+\kappa M/\tau)E .
 \end{aligned}
\end{equation}

\subsection{Coercivity}

\begin{proof}[Proof of Lemma~\ref{lem:cylinder}]
Set \(f=1/2-\Psi_{tt}\) and decompose \(Y=v_t e_t+Y_\theta\).
We claim that
\begin{equation}\label{eq:CL8}
 \begin{aligned}
 \operatorname{Hess}\Psi(Y,Y)+\tau^2\Psi_{tt}v^2
 &\ge \tfrac38 Q+f(|Y|^2-\tau^2v^2)\\
 &\quad-C_d M^2|v_t|^2-C_d M\mathbf 1_G Q .
 \end{aligned}
\end{equation}
Indeed, by \eqref{eq:C1}, the angular part is bounded below off \(G\) by
\((1-\Psi_{tt})|Y_\theta|^2\). Replacing \(Y_\theta\) by \(Y\) in this
bound and estimating the temporal and mixed terms by Young's inequality
costs at most \(|Y|^2/8+C_d M^2|v_t|^2\). On \(G\) the Hessian bound
gives the additional error in \eqref{eq:CL8}.

Testing \(S\) against \(fv\) yields
\begin{equation}\label{eq:CL9}
 \begin{aligned}
 \int f(|Y|^2-\tau^2v^2)
   &=-\langle Sv,fv\rangle-\int v\,a(Y,\nabla f)\\
   &\quad+\int f(I-a)(Y,Y)+\tau^2\int f(q-1)v^2\\
   &\ge -C_d M\tau^{-1}\|Sv\|_2 E^{1/2}
        -C_d M(\tau^{-1}+\eta+\kappa M)E .
 \end{aligned}
\end{equation}
Since \(\tau\ge1\), the definition of \(T\) and \eqref{eq:CL5} give
\begin{equation}\label{eq:CL10}
 \int |v_t|^2
 \le C_d\tau^{-2}\|Tv\|_2^2+C_d(\eta^2+\kappa^2M^2)E .
\end{equation}
Insert \eqref{eq:CL8}--\eqref{eq:CL10} into \eqref{eq:CL7} and use
\[
 C_d\kappa M\|Sv\|_2E^{1/2}
 \le \tfrac14\|Sv\|_2^2+C'_d\kappa^2M^2E .
\]
It follows that
\[
 \begin{aligned}
 \|Sv+Tv\|_2^2
  &\ge \tfrac34\|Sv\|_2^2+(1-C_d\kappa M^2/\tau)\|Tv\|_2^2\\
  &\quad+(\tfrac32-C_d\mathcal E)\kappa\tau E
       - C_d M\kappa\tau\int_G Q ,
 \end{aligned}
\]
where
\[
 \mathcal E=\eta/\kappa+\kappa M^2+M/\tau
       +M\eta+M^2(\eta^2+\kappa^2 M^2)+\kappa M^2/\tau .
\]
By decreasing \(c\) and increasing \(C\) in \eqref{eq:C2}, we may assume
that both \(C_d\mathcal E\) and \(C_d\kappa M^2/\tau\) are at most \(1/2\).
Finally, \eqref{eq:CL4} gives
\[
 \|Sv+Tv\|_2^2\le 2\|e^{\tau\Phi}Pw\|_2^2+2\|\mathcal Rv\|_2^2 .
\]
The last term is at most \(\kappa\tau E/2\) by \eqref{eq:C2} with \(C\)
sufficiently large depending on \(d,B_0\). This proves \eqref{eq:C3}.
\end{proof}

\subsection{Euclidean annuli in cylindrical coordinates}

In coordinates normalized at a center, consider
\[
 \mathcal L u=\operatorname{div}(A\nabla u)+b\cdot\nabla u,\qquad
 A(0)=I,\quad A=A^*,\quad \operatorname{Lip}(A)+\|b\|_\infty\le L .
\]
For \(x=r\theta\), \(r=R e^t\), set \(w(t,\theta)=u(x)\). The differential
of this coordinate map is \(r O_\theta\), where
\(O_\theta(\alpha e_t+V)=\alpha\theta+V\) is an isometry from
\(\mathbb R e_t\oplus T_\theta\mathbb S^{d-1}\) onto \(\mathbb R^d\).
The volume Jacobian is \(r^d\). Thus, with \(a=O_\theta^*A(x)O_\theta\),
the weak change of variables gives
\begin{equation}\label{eq:CL11}
 \begin{aligned}
 r^2(\mathcal L u)(x)
   &=r^{2-d}\operatorname{div}_g(r^{d-2}a\nabla_g w)
          +r\, O_\theta^*b(x)\cdot\nabla_g w\\
   &=\operatorname{div}_g(a\nabla_g w)+
       \bigl[(d-2)a e_t+r\,O_\theta^* b(x)\bigr]\cdot\nabla_g w .
 \end{aligned}
\end{equation}
On an annulus of outer radius \(r_{\max}\), differentiating
\(a-I=O_\theta^*(A(x)-I)O_\theta\) gives
\(\|a-I\|_{W^{1,\infty}}\le C_d Lr_{\max}\). Indeed,
\(O_\theta\) and its covariant derivative are bounded and
\(|A(x)-I|\le Lr\). The drift has norm at most \(C_d(1+Lr_{\max})\).
Thus \(Lr_{\max}\le c_d\kappa\) suffices for the coefficient hypotheses
of Lemma~\ref{lem:cylinder} with a dimensional drift bound.

Interior \(W^{2,2}\) regularity permits the application of the lemma to
\(\chi w\) for every smooth compactly supported cutoff \(\chi\). When
\(\mathcal L u=0\), the cylinder operator in \eqref{eq:CL11} satisfies
\[
 \begin{aligned}
 |P(\chi w)|&=|2a(\nabla\chi,\nabla w)+w\,P\chi|\\
 &\le C_d\bigl(|\nabla\chi||\nabla w|
       +(|\nabla^2\chi|+|\nabla\chi|)|w|\bigr).
 \end{aligned}
\]

\section{Height comparison on translated annuli}

Work in the ellipticity class of \eqref{eq:F6} with \(d\ge3\),
\(k=d-2\), \(L\le\delta_*N^{-40}\) and \(N\ge N_*\).
Let \(S=\{p_i\}\) be a finite set of small diameter. Assume that
\(B_{r_i}(p_i)\) are pairwise disjoint, \(0<r_i\le1\), that each
\(E_{p_i}(1)\) is interior to the domain, and that
\begin{equation}\label{eq:P}
 (1-\delta)N\le\widehat F_{p_i}(r)\le N
       \qquad(r_i\le r\le1).
\end{equation}
We write \(r_p=r_i\) for \(p=p_i\) and \(S_s=\{p\in S:r_p\le s\}\).
The diameter bound and \(\delta,\delta_*,1/N_*\) will be chosen small
in terms of \(d\). Our goal is to bound \(\sum_i r_i^k\) by a dimensional
constant and to control the cost of covering the complement.

Recall that \(d_p(y)=|B(p)^{-1/2}(y-p)|\). Define
\begin{equation}\label{eq:C4}
 g_p(r)=N^{-1}\log K_p(r),\qquad
 w_p(R)=N^{-1}\operatorname{osc}_{[cR,CR]}\widehat F_p+C L R N^{20}.
\end{equation}
The fixed interval in \eqref{eq:C4} may be enlarged by fixed factors,
always subject to \([cR,CR]\subset[r_p,1]\).
By \eqref{eq:F1}--\eqref{eq:F2}, uniformly for \(Re^t\) in this interval,
\[
 g_p(Re^t)=g_p(R)+tF_p(R)/N+O(w_p(R)),\qquad
 0.8\le F_p(R)/N\le 2 .
\]

\begin{lemma}[Comparison of translated heights]\label{lem:heights}
There is a vector \(V_p(R)\), independent of \(q\) and bounded by a
dimensional constant, such that for \(p,q\in S\) with \(|p-q|\le h\ll R\),
\begin{equation}\label{eq:C5}
 \begin{aligned}
 g_q(R)-g_p(R)
 &\ge \frac{F_q(R)}{N} V_p(R)\cdot\frac{q-p}{R}\\
 &\quad-C\bigl((h/R)^2+w_p(R)+w_q(R)+1/N\bigr).
 \end{aligned}
\end{equation}
Here the intervals in \eqref{eq:C4} contain \([Re^{-2},Re^2]\).
\end{lemma}

\begin{proof}
Write \(y=p+B(p)^{1/2}R e^t\theta\),
\(z=B(p)^{-1/2}(q-p)/R\), and \(t'=\log(d_q(y)/R)\).
Expansion of the norm gives, for \(|t|\le1\),
\begin{equation}\label{eq:C6}
 t'-t=-e^{-t}\theta\cdot z+O((h/R)^2+Lh).
\end{equation}
On the \(p\)-cylinder take the probability measure \(\mathbb P\)
with radial marginal \(dt/2\) on \([-1,1]\) and conditional angular
density proportional to \(|u(y)-u(p)|^2\). We have
\[
 \mathbb E_{\mathbb P}\exp\{2N[g_p(R e^t)-g_q(R e^{t'})]\}\le C .
\]
Indeed, the normalizing angular integral is comparable to \(K_p(Re^t)^2\).
After cancellation it suffices to integrate
\(|u(y)-u(p)|^2/K_q(R e^{t'})^2\) against \(dt\,d\theta\).
The change to the \(q\)-cylinder has bounded Jacobian and inverse, and
\(|t'|\le2\). On each sphere there the integral with \(u(q)\) in place
of \(u(p)\) is bounded by definition. The remaining constant is controlled
by \(|u(q)-u(p)|\le C K_q(R e^{t'})\) from \eqref{eq:F4}.

Jensen's inequality bounds the expectation of the difference of log
heights by \(C/N\). Substitution of their affine approximations and
\eqref{eq:C6}, using \(\mathbb E_{\mathbb P}t=0\), proves \eqref{eq:C5}
with \(V_p(R)=B(p)^{-1/2}\mathbb E_{\mathbb P}(e^{-t}\theta)\).
\end{proof}

\subsection{Angular concentration on the cylinder}

\begin{lemma}[Angular obstruction]\label{lem:angular}
Let \(p,q_1,\ldots,q_{d-1}\in S\) have diameter at most \(C_1s\).
For \(0<a\le C_1\) set
\[
 v_i=B(p)^{-1/2}(q_i-p)/s,\qquad
 m(\theta)=\max_i v_i\cdot\theta,\qquad G=\{\theta:m(\theta)>c_1a\}.
\]
Suppose that a smooth function \(\psi\) on the sphere satisfies
\[
 \|\psi\|_{C^3}\le C_2,\qquad
 \operatorname{Hess}_{\theta}\psi\ge c_2 I\quad\text{on }\mathbb S^{d-1}\setminus G .
\]
There are \(T,H_*,c_4>0\), depending only on \(d,c_1,C_1,c_2,C_2\),
with the following property. For every \(H_0\ge H_*\), take
\(R=H_0s/a\), \(\xi=c_4/H_0\) and \(J\) sufficiently large depending on
these data and \(H_0\). Then the conditions
\begin{equation}\label{eq:C7}
 \begin{aligned}
 Na^2&\ge J,\qquad \max_i (w_{q_i}(R)+w_p(R))\le \xi a^2,\\
 \max_i\sup_{|t|\le T}(g_{q_i}(R e^t)-g_p(R e^t))&\le \xi a^2
 \end{aligned}
\end{equation}
cannot all hold. The intervals in \eqref{eq:C4} must contain the radii
\(Re^t\) with \(|t|\le T+3\) at every center.
\end{lemma}

\begin{proof}
Let \(\Psi=2\psi/c_2-t^2/4\). Then \eqref{eq:C1} holds outside the
cylinder over \(G\). Fix \(T>4\) so large that, with
\(b_0=\min_{|t|\le1,\,\theta}\Psi(t,\theta)\),
\[
 \max_{T/2\le|t|\le T,\,\theta}\Psi(t,\theta)\le b_0-1 .
\]
All constants with subscript \(T\) below may also depend on the given
shape constants, independently of \(H_0\).

Assume \eqref{eq:C7} and set
\[
 y=p+B(p)^{1/2} R e^t\theta,\qquad U=\frac{u(y)-u(p)}{K_p(R)},
 \qquad \tau=F_p(R).
\]
The affine height estimate on \(|t|\le T+1\) gives
\[
 c e^{-C_T N\xi a^2}\le\|e^{-\tau t}U(t,\cdot)\|_2
 \le C e^{C_T N\xi a^2}.
\]
For a measurable angular set \(D\) write
\[
 \mathcal I(D)=\int_{[-T,T]\times D}
 e^{-2\tau t}(|U|^2+N^{-2}|\nabla U|^2)\,dt\,d\theta .
\]
Testing the cylinder equation with \(e^{-2\tau t}U\) times the square
of a radial cutoff supported in \((-T-1,T+1)\) gives
\(\mathcal I(\mathbb S^{d-1})\le C_T e^{C_T N\xi a^2}\).
At each \(q_i\) the analogous bound holds on \([-T-1,T+1]\), since the
height estimates are available up to \(T+3\).

We claim that \(\mathcal I(G)\le C_T e^{-c_T Na^2/H_0}\).
On the cap \(v_i\cdot\theta>c_1a\) let \(t'=\log(d_{q_i}(y)/R)\).
For \(|t|\le T\), \eqref{eq:C6} gives
\[
 t'-t\le -e^{-T}c_1 a^2/H_0
           +C_T\bigl(a^2/H_0^2+Ls\bigr)\le -c_T a^2/H_0 ,
\]
provided \(H_0\) is large and \(c_4\) small, since \(LR\le C\xi a^2\).
Also \(|t'-t|\le1\). With \(\tau_i=F_{q_i}(R)\), the height comparison
in \eqref{eq:C7} at \(t\) and the affine approximations yield
\[
 \frac{K_{q_i}(R)e^{\tau_i t'}}{K_p(R)e^{\tau t}}
 \le \exp\bigl(C_T N\xi a^2-c_T Na^2/H_0\bigr).
\]
The change to the \(q_i\)-cylinder has uniformly bounded differential
and inverse differential. Hence the integral over this cap is bounded
by the corresponding weighted integral at \(q_i\) times a constant and
the square of the preceding ratio, apart from the change of the additive
constant. For that term, \eqref{eq:F4} gives
\[
 e^{-\tau t}\frac{|u(q_i)-u(p)|}{K_p(R)}
 \le C e^{-\tau t}\frac{K_p(Re^t/2)}{K_p(R)}
 \le C e^{-cN}.
\]
Summing over \(i\) and taking \(c_4\) sufficiently small proves the claim.

Apply Lemma~\ref{lem:cylinder} to \(w=\chi U\), where \(\chi\) is a smooth
radial cutoff equal to one on \([-T/2,T/2]\) and supported in \((-T,T)\).
Take \(\kappa=c_3 a^2\) with \(c_3\) a sufficiently small fixed multiple
of \(H_0^{-1}\), then take \(\xi\) a sufficiently small fixed multiple of
\(c_3\). By \eqref{eq:CL11} the coefficient error is at most
\(C_T LR\le C_T\xi a^2\). Since \(\tau\asymp N\), all conditions in
\eqref{eq:C2} hold for \(J\) large enough.

Divide \eqref{eq:C3} by
\(\kappa\tau^3\exp(2\tau\kappa b_0-C_T N\xi a^2)\), choosing \(C_T\)
to account for the squared lower height bound on \([-1,1]\).
The left side is bounded below by a positive constant. The commutator
estimate following \eqref{eq:CL11} and the gap of one in \(\Psi\) bound
the first term on the right by
\(C_T(\tau\kappa)^{-1}e^{-c\tau\kappa}\).
The second term is bounded by \(C_T e^{-c_T Na^2/H_0}\), since changing
the weight in \(\mathcal I(G)\) costs at most
\(\exp(C_T\tau\kappa+C_T N\xi a^2)\). These bounds contradict the lower
bound for \(J\) sufficiently large.
\end{proof}

\subsection{Two applications of the angular obstruction}

\begin{corollary}[Unilateral flatness]\label{cor:unilateral}
Fix \(\epsilon>0\) and \(A_0\ge1\). If \(\operatorname{diam} S\),
\(\delta,\delta_*,1/N_*\) are sufficiently small in terms of
\(d,\epsilon,A_0\), then for every \(x\) and \(s>0\),
\(S_s\cap B_{A_0s}(x)\) lies within \(\epsilon s\) of an affine \(k\)-plane.
\end{corollary}

\begin{proof}
If the conclusion fails, successive selection of points at distance
greater than \(\epsilon s\) from the preceding affine span gives \(d\)
vertices. The product of the singular values of the edge matrix at
any vertex is at least \((\epsilon s)^{d-1}\), by the volume formula.
The upper bound on the edge lengths therefore gives a lower bound
\(c_\epsilon s\) for the least singular value, with dependence on
\(A_0,d\) understood.

In normalized coordinates at any vertex the \(v_i\) span a hyperplane
\(V\), with \(\max_i|v_i\cdot\theta|\ge c_\epsilon|\pi_V\theta|\).
Set \(a=1\) and
\[
 \psi=\sum_i v_i\cdot\theta+\gamma|\pi_V\theta|^2 .
\]
On \(m\le c_1\), writing \(t=|\pi_V\theta|\), the angular Hessian on
unit vectors is bounded below by
\[
 c_\epsilon t-2(d-1)c_1+2\gamma(1-2t^2).
\]
Indeed, the squared length of the projection of any unit tangent vector
onto \(V\) is at least \(1-t^2\). Choosing \(\gamma\ll c_\epsilon\) and
then \(c_1\ll\gamma\) gives a uniform positive lower bound.

Fix \(T,H_0,J,\xi\) as in Lemma~\ref{lem:angular}, increasing \(H_0\)
before fixing \(J,\xi\) so that \(H_0e^{-T-3}\ge1\).
For \(R=H_0s\) take \(p\) to be the vertex maximizing \(g_p(R)\).
If \(Re^{T+3}\le1\), all required intervals are available since
\(r_i\le s\). By \eqref{eq:P} the normalized slopes differ by at most
\(C(\delta+LR)\), and \(w_{p_i}(R)\le C_T(\delta+\delta_*)\).
Thus \eqref{eq:C7} holds for the stated smallness choices, a contradiction.
When \(Re^{T+3}>1\) the conclusion follows from the diameter bound alone.
\end{proof}

\begin{corollary}[A surrounding simplex]\label{cor:surround}
Let \(p,q_1,\ldots,q_{k+1}\in S\), where the \(q_i\) span a simplex of
diameter at most \(C_1s\) in an affine \(k\)-plane \(P\). Suppose that
the simplex contains the \(k\)-disk of radius \(cs\) centered at the
orthogonal projection of \(p\) onto \(P\). For
\(0<a=\operatorname{dist}(p,P)/s\le a_0\), the conditions in
\eqref{eq:C7} are incompatible, with \(a_0\) and the shape constants of
Lemma~\ref{lem:angular} depending only on \(d,c,C_1\).
\end{corollary}

\begin{proof}
The transformed simplex with vertices \(v_i\) has affine span \(v+V\),
where \(v\perp V\), \(|v|\asymp a\). It contains a disk of fixed radius
about \(v\). Indeed, the normalizing linear map has bounded condition
number and the projected center moves by \(O(a)\) after normalization.
It follows that \(m(\theta)\ge v\cdot\theta+c'|\pi_V\theta|\).
Write \(z=\theta\cdot(-v/|v|)\). On \(m\le c_1a\) we then have
\(z\ge-1/10\) and \(|\pi_V\theta|\le Ca\), provided \(c_1\) is small.

Take
\[
 \psi=-z+\tfrac15\bigl(z^2+|\pi_V\theta|^2\bigr).
\]
The quantity in parentheses is the squared projection \(t^2\) onto
the hyperplane \(V+\mathbb R v\). As in the preceding proof,
\(\operatorname{Hess}_\theta\psi\ge [z+(2/5)(1-2t^2)]I\).
The expression \(z+(2/5)(1-2z^2)\) is concave and positive at both
endpoints of \([-1/10,1]\). Since \(t^2-z^2=O(a^2)\), the stated
incompatibility follows from Lemma~\ref{lem:angular} for small \(a_0\).
\end{proof}

\section{Flatness for small absolute frequency drop}

This section treats annuli of radius \(\sqrt N h\) about centers
separated by distances at most \(Kh\). The bound on the squared deviation is
linear in the absolute frequency drop, even when that drop is arbitrarily
small.

Let \(d\ge2\) and \(\operatorname{div}(B\nabla u)+b\cdot\nabla u=0\),
where \(B\) is symmetric, uniformly elliptic and Lipschitz, and \(b\) is
bounded. As before, write \(L=\operatorname{Lip}(B)+\|b\|_\infty\).
Constants in this section depend only on \(d\), the ellipticity bounds
and a fixed number \(K\ge1\).

Let \(p_0,\ldots,p_{d-1}\) have diameter at most \(Kh\), set
\(R=\sqrt N h\), and suppose the adapted balls of radius \(8R\) are
interior to the domain. Use coordinates \(x=p_i+RB(p_i)^{1/2}y\), in which
\(v_i(y)=u(x)-u(p_i)\) solves \(\operatorname{div}(a_i\nabla v_i)+c_i\cdot\nabla
v_i=0\), with \(a_i(0)=I\) and \(\operatorname{Lip}(a_i)+\|c_i\|_\infty\le C LR\).
Let
\[
 \begin{aligned}
 \mu_i&=a_i\nu\cdot\nu,&
 H_i(r)&=\int_{\partial B_r}\mu_i v_i^2,\\
 D_i(r)&=\int_{B_r}a_i\nabla v_i\cdot\nabla v_i,&
 F_i^{\mathrm{en}}(r)&=rD_i(r)/H_i(r).
 \end{aligned}
\]
In this section only, abbreviate the energy frequency
\(F_i^{\mathrm{en}}\) by \(F_i\).

\begin{lemma}[Flatness under small absolute frequency drop]\label{lem:small}
Assume \(0.9N\le F_i\le N\) on \([1/4,8]\). Set
\[
 W=\max_i\big(F_i(8)-F_i(1/4)\big)_+ +C_0 LR N^{20}.
\]
There exist \(N_0,C_0\) sufficiently large and \(w_0>0\) sufficiently
small such that, for \(N\ge N_0\) and \(W\le w_0\),
\begin{equation}\label{eq:sv}
 \frac{\sigma_{\min}([p_1-p_0,\ldots,p_{d-1}-p_0])^2}{h^2}
 \ \le\ C\,\frac{W}{N}.
\end{equation}
Here the least singular value is taken on the domain \(\mathbb R^{d-1}\). The
conclusion also holds for any fixed comparable bounds \(cN,CN\),
with constants allowed to depend on \(c,C\), and for the flux frequency
or \(\widehat F_i-1\) in place of the energy frequency.
\end{lemma}

\begin{proof}
The alternative frequencies differ from \(F_i^{\mathrm{en}}\) by
\(O(LR(N+1)^2)\) on the stated interval by \eqref{eq:F1} and
\eqref{eq:F3}. Increasing \(C_0\) and adjusting the comparable bounds
reduces the proof to the energy frequency. We give the argument for
\(0.9N\le F_i\le N\), using only \(F_i\asymp N\).

\smallskip
\noindent\emph{Step 1. Control of the radial derivative.}
Write \(\delta=LR\) and omit subscripts temporarily. Let \(I(r)=\int_{\partial B_r}
v\,a\nabla v\cdot\nu\), \(J(r)=\int_{\partial B_r}(a\nabla v\cdot\nu)^2/\mu\). On
this fixed range of radii,
\[
 \begin{aligned}
 |D-I|&\le C\delta(D+H),\\
 H'&=\tfrac{d-1}{r}H+2I+O(\delta H),\\
 D'&=\tfrac{d-2}{r}D+2J+O(\delta D).
 \end{aligned}
\]
These follow from the trace and Rellich identities used to prove
\eqref{eq:F2}, applied in the rescaled coordinates. They hold almost everywhere in
\(r\). Consequently, with
\(s=\log r\),
\[
 \begin{aligned}
 F'&=\frac{2r}{H}\left(J-\frac{I^2}{H}\right)+O(\delta N^2),\\
 \partial_s\log\sqrt{e^{(1-d)s}H(e^s)}
 &=F(e^s)+O(\delta N).
 \end{aligned}
\]
The nonnegative main term in \(F'\) has integral at most \(CW\).
Write \(\lambda_i=F_i(1)\), \(a_i^*=\sqrt{H_i(1)}\). Then
\begin{equation}\label{eq:pinch2}
 |F_i(r)-\lambda_i|\le C W,\qquad
 \sqrt{r^{1-d}H_i(r)}=a_i^* r^{\lambda_i}e^{O(W)}.
\end{equation}
In particular \(U_i(s,\theta)=v_i(e^s\theta)/(a_i^* e^{\lambda_i s})\) has angular
\(L^2\) norm \(1+O(W+\delta)\). On \(J_0=[\log(1/2),\log 4]\) one has
\begin{equation}\label{eq:pinch3}
 \|\partial_s U_i\|_{L^2(J_0\times \mathbb S^{d-1})}\le C\sqrt W,\qquad
 \|\nabla_S U_i\|_{L^2(J_0\times \mathbb S^{d-1})}\le CN.
\end{equation}
For the angular estimate, test the equation with \(\eta(r)^2 r^{-2\lambda_i}v_i\),
where \(\eta=1\) on \([1/2,4]\) and is supported in \((1/4,8)\). This gives \(\int
\eta^2 r^{-2\lambda_i}|\nabla v_i|^2\le C N^2(a_i^*)^2\) using \eqref{eq:pinch2}. For the
first estimate, integrate the expression for \(F'\), using \(J-I^2/H=\int_{\partial
B_r}\mu|a\nabla v\cdot\nu/\mu-(I/H)v|^2\). Replacing \(rI/H\) by \(\lambda_i\) costs
\(O(W^2)\) in squared norm. Replacing the conormal derivative divided by \(\mu\) by
the radial derivative costs \(O(\delta^2 N^2)\) by the weighted energy estimate.
This proves \eqref{eq:pinch3}.

\smallskip
\noindent\emph{Step 2. Homogeneous approximation on a common interval.} The \(d\) affine
functions \(\log a_i^*+\lambda_i s\) have at most \(\binom d2\) crossings of
distinct graphs. Thus there is an interval \(J\subset[0,\log 2]\) of length at least
\(\ell_d>0\) and one index, relabelled \(0\), whose function is largest throughout
\(J\). Relabelling changes the smallest singular value by at most a dimensional
factor because the column changes give an invertible matrix with bounded inverse.
Normalize \(a_0^*=1\) by dividing \(u\) by it. Use coordinates centered at \(p_0\).
Write \(\lambda=\lambda_0\), \(U=U_0\), \(S=\mathbb S^{d-1}\). We claim that some
spherical harmonic \(P\) of degree \(m\) satisfies
\begin{equation}\label{eq:pinch4}
 \begin{gathered}
 |m-\lambda|\le C\sqrt W,\qquad \tfrac12\le\|P\|_{L^2(S)}\le 2,\\
 \|U-P\|_{L^2(J\times S)}
   +N^{-1}\|\nabla_S(U-P)\|_{L^2(J\times S)}\le C\sqrt W.
 \end{gathered}
\end{equation}

On the cylinder \(J_0\times S\) put \(Q=e^{(1-\lambda)s}(I_d-a_0)\nabla v_0\),
decomposed into radial and spherical components \(Q_r,Q_T\). The divergence equation
gives
\[
 \begin{aligned}
 &U_{ss}+(2\lambda+d-2)U_s+(\Delta_S+\lambda(\lambda+d-2))U\\
 &\hspace{35mm}=\partial_s Q_r+\operatorname{div}_S Q_T +G,
 \end{aligned}
\]
where
\[
 G=(\lambda+d-2)Q_r-e^{(2-\lambda)s}c_0\cdot\nabla v_0.
\]
Thus \(\|Q\|_2\le C\delta N,\ \|G\|_2\le C\delta N^2\). Choose a fixed smooth
nonnegative compactly supported probability density \(\psi\) in the interior of
\(J_0\), and let \(\bar U=\int \psi U\,ds\). By \eqref{eq:pinch3},
\(\sup_{J_0}\|U(s)-\bar U\|_{L^2(S)}\le C\sqrt W\). Averaging the equation in \(s\)
gives
\[
 \begin{gathered}
 (\Delta_S+\lambda(\lambda+d-2))\bar U = f+\operatorname{div}_S g,\\
 \|f\|_2\le CN\sqrt W,\qquad \|g\|_2\le C\delta N .
 \end{gathered}
\]
Let \(m\) be the nearest nonnegative integer to \(\lambda\). In each spherical
harmonic degree \(k\ne m\), \(|k(k+d-2)-\lambda(\lambda+d-2)|\ge c(k+N)\).
Orthogonality, including Bessel's inequality applied to the normalized gradients of
nonconstant spherical harmonics, gives
\[
 \begin{aligned}
 \|\bar U-P\|_2&\le C(\|f\|_2/N+\|g\|_2),\\
 \|\nabla_S(\bar U-P)\|_2&\le C(\|f\|_2+N\|g\|_2),
 \end{aligned}
\]
where \(P\) is its degree-\(m\) projection. In the second estimate use also the
stronger denominator \(\gtrsim k^2\) for \(k>3\max\{\lambda,N\}\). In particular,
\(\|\bar U-P\|_2\le C\sqrt W\), so that
\(1/2\le\|P\|_2\le2\) for small \(w_0\). Projection of the same equation to degree
\(m\) gives \(|\lambda-m|\le C\sqrt W\). Finally test the cylinder equation for
\(E=U-P\) with \(\zeta(s)^2 E\), with \(\zeta=1\) on \([0,\log2]\) and compactly
supported in \(J_0^\circ\). The extra forcing from \(P\) has norm \(O(N\sqrt W)\).
Integration by parts and Young's inequality give
\[
 \|\zeta\nabla_{s,S} E\|_2^2\le
 C N^2\|E\|_2^2+C\|Q\|_2^2+C(\|G\|_2+N\sqrt W)\|E\|_2\le C N^2 W.
\]
This proves \eqref{eq:pinch4}. Put \(P_m(x)=|x|^mP(x/|x|)\) and
\(D_eP=(\partial_eP_m)|_S\). By the polar formula for \(\partial_e\),
\eqref{eq:pinch3} and \eqref{eq:pinch4} imply, uniformly for unit \(e\),
\begin{equation}\label{eq:pinch5}
 \|e^{-\lambda s}\partial_e v_0(e^s\theta)-e^{-s}D_e P(\theta)\|_{L^2(J\times S)}
 \le C N\sqrt W.
\end{equation}

\smallskip
\noindent\emph{Step 3. Overlap of annuli.} Write \(z_i=B(p_0)^{-1/2}(p_i-p_0)/R\), so
\(|z_i|\le C_K/\sqrt N\). A point \(X=e^s\theta\) in the coordinates at \(p_0\) has
coordinates at \(p_i\) given by \(y_i=T_i(X-z_i)\) where
\(T_i=B(p_i)^{-1/2}B(p_0)^{1/2}=I_d+O(\delta)\). For \(s\in J\),
\(r_i=|y_i|\in[1/2,4]\) and
\[
 \log(r_i/e^s)=-e^{-s}\theta\cdot z_i+O_K(1/N+\delta).
\]
By the maximality on \(J\),
\begin{equation}\label{eq:pinch6}
a_i^* r_i^{\lambda_i} e^{-\lambda s}\le C_K\exp(-\lambda_i e^{-s}\theta\cdot
z_i).
\end{equation}
The changes from \((s,\theta)\) to \((\log r_i,y_i/r_i)\) have uniformly bounded
Jacobian and inverse Jacobian on this region. Moreover
\[
 \big|u(p_i)-u(p_0)\big|\le C\sqrt N\,4^{-\lambda}.
\]
Indeed the centers lie in \(B_{1/8}\) in the coordinates at \(p_0\) for \(N\) large.
The interior \(L^2\)-to-supremum estimate and \(\int_{B_{1/4}}v_0^2\le
C(D_0(1/4)+H_0(1/4))\), followed by \eqref{eq:pinch2}, prove the claim.

Let \(\Omega_M=\{\theta\in S: |\theta\cdot z_i|\le M/N\ \forall i\}\). On the cap
\(D_i^+=\{\theta:\theta\cdot z_i>M/N\}\),
\eqref{eq:pinch6}, the change of coordinates and the angular norm bounds on
\(U_i\) give
\[
 \|U\|_{L^2(J\times D_i^+)}\le C_K(e^{-cM}+\sqrt N\,4^{-\lambda}).
\]
By \eqref{eq:pinch4} and \(P(-\theta)=(-1)^m P(\theta)\), we may include
the opposite cap as well. Summing in \(i\) gives
\[
 \|P\|_{L^2(S\setminus\Omega_M)}\le C_K(e^{-cM}+\sqrt N\,4^{-\lambda}+\sqrt W).
\]
Testing the eigenfunction equation for \(P\) with \(\chi^2 P\), where \(\chi=0\) on
\(\Omega_M\), \(\chi=1\) off \(\Omega_{2M}\), and \(\|\nabla_S\chi\|_\infty\le
C_K\sqrt N/M\), gives
\begin{equation}\label{eq:pinch7}
 \sup_{|e|=1}\|D_eP\|_{L^2(S\setminus\Omega_{2M})}
 \le C_K N(e^{-cM}+\sqrt N\,4^{-\lambda}+\sqrt W).
\end{equation}
Such a Lipschitz cutoff is obtained from \(\max_i|\theta\cdot z_i|\). We fix \(M\)
sufficiently large, then \(N_0\) sufficiently large and \(w_0\) sufficiently small.
Write \(\Omega=\Omega_{2M}\).

If the \(z_i\), \(1\le i\le d-1\), fail to span a hyperplane then the
left side of \eqref{eq:sv} is zero. Otherwise let \(V\) be their span. Some unit
\(e\in V\) has \(\|D_eP\|_{L^2(\Omega)}\ge c N\). Indeed, complete an orthonormal
basis \(e_1,\ldots,e_{d-1}\) of \(V\) by a unit normal \(\nu\). Since
\(\partial_{\nu\nu}P_m=-\sum_j\partial_{e_j e_j}P_m\),
\[
 \int_S|\nabla\partial_\nu P_m|^2\le d\sum_j\int_S|\nabla\partial_{e_j}P_m|^2.
\]
For a homogeneous harmonic polynomial \(Q\) of degree \(k\) one has \(\int_S|\nabla
Q|^2=k(2k+d-2)\int_S Q^2\). Apply this for degree \(m-1\ge1\) and then degree \(m\)
to see that some \(D_eP\), \(e\in V\), has full sphere norm at least \(cN\).
By \eqref{eq:pinch7} and the cap bound for \(P\), after the choices above,
\[
 \|D_eP\|_{L^2(\Omega)}\ge cN,\qquad \|P\|_{L^2(\Omega)}\ge c.
\]

\smallskip
\noindent\emph{Step 4. Elimination of lower order terms.}
Write \(F(X)=v_0(X)\), \(\alpha_i=u(p_i)-u(p_0)\) in the normalized scale. The Euler
operator \(y_i\cdot\nabla_{y_i}\) equals \((X-z_i)\cdot\nabla_X\), even though
\(T_i\) need not be orthogonal. Equations \eqref{eq:pinch3} and \eqref{eq:pinch6} on
\(\mathcal D=J\times\Omega\) yield
\[
 \|e^{-\lambda s}[(X-z_i)\cdot\nabla F-\lambda_i(F-\alpha_i)]\|_{L^2(\mathcal D)}
 \le C_{K,M}\sqrt W.
\]
Subtract the corresponding expression at \(p_0\) and use the triangle inequality.
Let \(\beta\) denote the square root of the left side of \eqref{eq:sv}. Since
\(\sigma_{\min}([z_1,\ldots,z_{d-1}])\ge c\beta/\sqrt N\), the unit vector \(e\)
above is a linear combination of columns with coefficient norm at most \(C\sqrt
N/\beta\). Consequently for some real \(a,b_*\),
\begin{equation}\label{eq:pinch8}
 \|e^{-\lambda s}\partial_e F-aU-b_*e^{-\lambda s}\|_{L^2(\mathcal D)}
 \le C_{K,M}\sqrt{NW}/\beta.
\end{equation}
We show that the left side is at least \(cN\) uniformly in both
coefficients. To this end, let \(\Pi\) act on \(L^2(J)\) by orthogonal projection
off the span of \(e^{-\lambda s}\), and extend it in the radial variable to
\(\mathcal D\). Both \(\|\Pi 1\|_{L^2(J)}\) and \(\|\Pi e^{-s}\|_{L^2(J)}\) are
bounded below by \(c_d>0\), since the normalized exponential has \(L^1(J)\) norm
\(O(N^{-1/2})\). Thus by \eqref{eq:pinch4} and \eqref{eq:pinch5} the projected norm is bounded
below by
\[
 \|(\Pi e^{-s})D_eP-a(\Pi 1)P\|_{L^2(\mathcal D)}
 -C\sqrt W(N+|a|).
\]
The two displayed tensors are orthogonal because \(\Omega=-\Omega\) and their
angular factors have opposite parity. The norm of their difference is therefore at
least \(c(N+|a|)\) by the
lower bounds on \(\Omega\). Decreasing \(w_0\) absorbs the error. Thus
\eqref{eq:pinch8} implies \(cN\beta\le C_{K,M}\sqrt{NW}\), which gives
\eqref{eq:sv}. The projection eliminates the constant term exactly, so the
argument also covers \(W=0\).
\end{proof}

\section{A geometric packing lemma}

The packing argument requires a measure supported on the given centers.
It must give sufficient mass to each ball used for sampling and must also
control the scales at which the approximating plane has a hole. We arrange
both properties by assigning a scale to each atom. Auxiliary centers enter
only in the application of the discrete Reifenberg theorem.

Fix \(1\le k<d\), \(0<b<10^{-4}\) and \(0<\epsilon\le c_d b\), with \(c_d\)
sufficiently small. Let \(S=\{p_i\}\) be finite and suppose that the balls
\(B_{r_i}(p_i)\) are pairwise disjoint, with \(0<r_i\le R_*\) and \(R_*\)
dyadic. Write \(r_p=r_i\) when \(p=p_i\). For dyadic \(s\le R_*\), let
\(X_s\) be a maximal \(bs/10\)-separated subset of \(S_s=\{p\in S:r_p\le s\}\).
We call \((x,s)\), with \(x\in X_s\), a node. Assume that at each node there
is an affine \(k\)-plane \(P\) satisfying
\[
 \operatorname{dist}(w,P)\le\epsilon s
 \qquad (w\in S_s\cap B_{10s}(x)).
\]
We call such a plane a fitting plane. A node is \emph{bad} if some fitting
plane contains a point of \(B_s(x)\) at distance at least \(bs\) from \(S_s\).
At every other node, called \emph{good}, fix a fitting plane \(P_{x,s}\).
The proof also applies if one fixes a fitting plane at each node in advance
and tests only that plane. Put
\[
  \mathcal B(y,R)=\sum_{\substack{(x,s)\ \mathrm{bad}\\
                              x\in B_R(y),\ s\le R}}s^k .
\]

An atom of weight \(w\) at \(p\in S\) with tag \(a\ge r_p\) contributes
\(w\delta_p\) to \(\nu_t\) precisely when \(a\le t\). We add contributions
at coincident points. For a positive measure \(\lambda\) set
\[
 \beta_\lambda(x,t)^2=t^{-k-2}\inf_P
       \int_{B_t(x)}\operatorname{dist}(z,P)^2\,d\lambda(z),
\]
where the infimum is over affine \(k\)-planes. We use two sums, both over
dyadic scales,
\[
 \begin{aligned}
 E(y,R)&=\sum_{t\le R}\int_{B_R(y)}\beta_{\nu_t}(x,t)^2\,d\nu_t(x),\\
 \widehat E(y,R)&=\sum_{t\le R}\sum_{x\in X_t\cap B_R(y)}
       t^{-2}\inf_P\int_{B_{10t}(x)}\operatorname{dist}(z,P)^2\,d\nu_t(z).
 \end{aligned}
\]

\begin{lemma}[Packing criterion]\label{lem:geometric}
There is a finite family of tagged atoms and there are constants
\(c,A,\eta>0\), depending only on \(d,k,b\), with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The family contains \(r_i^k\delta_{p_i}\) with tag \(r_i\) for every
\(i\), and \(s^k\delta_x\) with tag \(s\) for every bad node. In particular,
\(\mathcal B(y,R)\le\nu_R(B_R(y))\).
\item For every dyadic \(s\le R_*\) and every \(x\in S_s\),
\(\nu_s(B_{2s}(x))\ge c s^k\).
\item Fix a dyadic \(R\le R_*\). Suppose that
\(\nu_t(B_t(y))\le A t^k\) for all \(y\) and all dyadic \(t\le R/2\).
If either
\[
 \sup_y E(y,R/2)\le\eta R^k
 \quad\text{or}\quad
 \sup_y\widehat E(y,R/2)\le\eta R^k,
\]
then \(\nu_R(B_R(y))\le A R^k\) for every \(y\).
\end{enumerate}
\end{lemma}

\subsection{Construction}

Choose a large dyadic integer \(M\), to be fixed below, and put \(\Lambda=16M\).
Include all atoms in part~\textup{(i)} of Lemma~\ref{lem:geometric}.
We call these the original atoms and the direct atoms, respectively.
For each bad node \((x,s)\), set \(p_0=x\) and choose successive points
\(p_j\in S\cap B_{\Lambda s}(x)\) at distance at least \(s\) from the
affine span of \(p_0,\ldots,p_{j-1}\). If the construction stops before
\(p_k\), call the node \emph{thin}. In this case \(S\cap B_{\Lambda s}(x)\)
is contained in the \(s\)-neighborhood of an affine \((k-1)\)-plane.
Otherwise call the node \emph{spanning} and add the atoms
\(s^k\delta_{p_j}\), \(1\le j\le k\), each with tag \(\Lambda s\).
Disjointness gives \(r_{p_j}\le\Lambda s\), as required.

For a fixed scale \(s\) and \(H\ge1\), the number of atoms arising from
nodes at scale \(s\) in any ball of radius \(Hs\) is bounded by a constant
depending on \(H,d,k,b,\Lambda\). Indeed the nodes lie in a concentric
ball of radius \((H+\Lambda)s\) and are \(bs/10\)-separated. The same
bound holds for original atoms of radii in \((s/2,s]\) by disjointness.

\subsection{A lower bound by deformation of a disk}

\begin{proof}[Proof of Lemma~\ref{lem:geometric}\textup{(ii)}]
For \(x\in S_s\), choose \(x_0\in X_s\) with \(|x-x_0|\le bs/10\).
If \((x_0,s)\) is bad, its direct atom gives the bound. Otherwise let \(D\)
be the closed disk of radius \(s/4\) in \(P_{x_0,s}\) centered at the
orthogonal projection of \(x_0\). Each point of \(D\) is within \(bs\) of
\(S_s\).

For \(t=s,s/2,\ldots\), put \(h_v(z)=(10bt-|z-v|)_+\) for \(v\in X_t\)
and \(H(z)=\sum_v h_v(z)\). Let \(T_v=\pi_{P_{v,t}}\) at good nodes,
where \(\pi_P\) denotes orthogonal projection, and let \(T_v\) be the
identity at bad nodes. The continuous map
\[
 T_t(z)=z+\frac{\sum_v h_v(z)(T_v(z)-z)}{\max\{bt,H(z)\}}
\]
moves each point by at most \(11bt\), since
\(\operatorname{dist}(v,P_{v,t})\le\epsilon t\) at good nodes.

Follow a point of \(D\) under these maps in decreasing order of \(t\).
Suppose that its position \(z\) before the step at \(t\) satisfies
\(\operatorname{dist}(z,S_t)\le6bt\). Then \(H(z)\ge bt\) by the net
property. If \(h_v(z)>0\) at a bad node, assign the path to its direct
atom. Otherwise \(T_t(z)\) is a convex combination of the projections
\(z_v=T_v(z)\in P_{v,t}\cap B_t(v)\) for \(h_v(z)>0\). Choose
\(w_v\in S_t\) within \(bt\) of \(z_v\). For any one participating
\(v_0\), all \(w_v\) belong to \(B_{10t}(v_0)\). Thus
\(\operatorname{dist}(z_v,P_{v_0,t})\le(b+\epsilon)t\).
The same estimate holds for \(T_t(z)\) by convexity, and its projection
onto \(P_{v_0,t}\) belongs to \(B_t(v_0)\). Goodness at \(v_0\) yields
\(w\in S_t\) with \(|T_t(z)-w|\le3bt\). If \(r_w>t/2\), assign the path
to the original atom at \(w\). Otherwise
\(\operatorname{dist}(T_t(z),S_{t/2})\le6b(t/2)\), as needed for the next step.

Compose the maps down to a scale below \(\min_i r_i\), continuing to
apply them even after an assignment. Every path has then been assigned
an atom. The total displacement from scale \(t\) onward is at most \(22bt\).
The final image is therefore covered by the balls of radius \(40bt\)
about the assigned centers. These centers lie in \(B_{2s}(x)\) and their tags
are at most \(s\). For each assigned atom the scale \(t\) is unique,
since an original atom is used only when \(t/2<r_w\le t\).

Let \(T\) be the composition followed by projection onto \(P_{x_0,s}\).
On \(D\), \(|T(z)-z|\le22bs<s/8\). For each \(y\) in the concentric disk
of radius \(s/8\), the map \(z\mapsto y+z-T(z)\) sends \(D\) into itself.
Brouwer's fixed point theorem gives \(y\in T(D)\). Projecting the covering
balls and counting each atom only once, we conclude that
\[
 s^k\le C_{d,k,b}\sum_{\text{assigned atoms}}t^k
       \le C_{d,k,b}\,\nu_s(B_{2s}(x)).
 \qedhere
\]
\end{proof}

\subsection{Thin nodes}

Assume the upper bound in Lemma~\ref{lem:geometric}\textup{(iii)} through
scale \(R/2\). For each thin node with \(Ms\le R_*\) choose a nearest
\(v\in X_{Ms}\) to \(x\). Then \(|v-x|\le bMs/10\) and \((v,Ms)\) is bad.
Indeed, let \(U\) be the \((k-1)\)-plane in the definition of thinness.
In a fitting plane at \(v\), choose a unit direction orthogonal to the
direction space of \(U\). From the projection of \(v\), move \(Ms/2\)
in one of the two senses along this direction so that the distance to
\(U\) is at least \(Ms/2\). The resulting point lies in \(B_{Ms}(v)\)
and is at distance at least \(Ms/2-s>bMs\) from \(S\cap B_{\Lambda s}(x)\).
Points outside \(B_{\Lambda s}(x)\) are farther away.

All \(x\) assigned to the same \((v,Ms)\) lie in \(B_{bMs/10}(v)\).
Taking the plane \(U\) of any one of these nodes puts all the others
in its \(s\)-neighborhood. Volume comparison there, using separation by
\(bs/10\), bounds their number by \(C_{d,k,b} M^{k-1}\). The constant is
independent of \(M\). Consequently
\[
 \sum_{\substack{(x,s)\ \mathrm{thin}\\x\in B_R(y),\ s<R/(8M)}}s^k
 \le \frac{C_{d,k,b}}{M}
       \sum_{\substack{(v,t)\ \mathrm{bad}\\v\in B_{2R}(y),\ t\le R/8}}t^k
 \le \frac{C'_{d,k,b}}{M} A R^k.
\]
The last inequality follows from the direct atoms and a cover of
\(B_{2R}(y)\) by a bounded number of balls of radius \(R/2\). Fix \(M\)
so that \(C'_{d,k,b}/M\le1/4\). The remaining thin nodes in \(B_R(y)\),
with \(R/(8M)\le s\le R\), contribute at most \(C_{d,k,b,M}R^k\) by net
separation.

\subsection{Auxiliary points for spanning nodes}

Let \(Q\) be the affine span of \(p_0,\ldots,p_k\) at a spanning node
\((x,s)\). There is a point \(z\in Q\cap B_s(x)\) satisfying
\[
 \gamma s\le\operatorname{dist}(z,S)\le s,\qquad \gamma=c'_d b>0 .
\]
The upper bound follows from \(x\in S\). For the lower bound normalize
\(x=0,\ s=1\) and suppose that every point of \(Q\cap B_1\) is within
\(\gamma\) of \(S\). Choose an orthonormal basis \(e_1,\ldots,e_k\) of
\(Q\). The approximating centers for \(e_j/2\) belong to \(S_1\), since
disjointness implies \(S\cap B_1\subset S_1\). For a fitting plane \(P\)
witnessing badness, \(0\) is within \(\epsilon\) of \(P\) and each
\(e_j/2\) is within \(\gamma+\epsilon\) of \(P\). Writing \(P^\perp\)
for its normal space gives
\(\|\pi_{P^\perp}|_Q\|\le2\sqrt k(\gamma+2\epsilon)\).
The reverse angle bound is the same, since the direction spaces have
equal dimension. Each \(w\in P\cap B_1\) is therefore within
\(C_d(\gamma+\epsilon)<b/8\) of \(Q\), by the choice of \(c_d,c'_d\).
Now \((1-b/4)\pi_Q(w)\) lies in \(Q\cap B_{1-b/4}\) within \(3b/8\)
of \(w\). Its approximating center is in \(S_1\) and within \(b\) of
\(w\), contradicting the choice of \(P\).

The columns \((p_j-x)/s\), \(1\le j\le k\), have norm at most \(\Lambda\)
and successive Gram--Schmidt lengths at least one. Their matrix has least
singular value at least \((\sqrt k\Lambda)^{1-k}\) by taking the product
of its singular values. Thus \(z\) is an affine combination of the
\(p_j\) with coefficients bounded by \(C_{d,\Lambda}\). In particular,
for every affine \(k\)-plane \(V\),
\begin{equation}\label{eq:G1}
 \operatorname{dist}(z,V)^2
 \le C_{d,\Lambda}\sum_{j=0}^k\operatorname{dist}(p_j,V)^2 .
\end{equation}

Associate the ball \(B_{as}(z)\), \(a=\gamma/10\), to the spanning node.
We color these balls with \(J=J(d,k,b)\) colors so that balls of each
color are pairwise disjoint. Indeed,
intersecting balls of scales \(s'\le s\) satisfy
\(\gamma s\le s'+a(s+s')\), so \(s'\ge\gamma s/2\). At each comparable
dyadic scale the net centers of intersecting balls lie within
\(C_\gamma s\) of one another and are separated at that scale. The
intersection graph has bounded degree, and a greedy coloring gives the
partition. Give the original balls a separate color. For these take
\(z=p_i\), \(s=r_i\) and the identity in place of \eqref{eq:G1}.

\subsection{Comparison of Jones numbers}

For any subcollection of a single color put
\(\sigma=\sum_z\rho_z^k\delta_z\), where \(\rho_z\) is the radius of its
ball. Write \(x_z\) for the corresponding node center, with \(x_z=z\)
for the original balls. Fix a dyadic \(D_0>(2\Lambda+5)/a\). For dyadic
\(t>0\) we have
\begin{equation}\label{eq:G2}
 \beta_\sigma(z,t)^2
 \le C_0\beta_{\nu_{D_0t}}(x_z,D_0t)^2
 \qquad(\rho_z\le t).
\end{equation}
Indeed, disjointness implies that every other center in \(B_t(z)\) has
radius at most \(t\). The associated scales are at most \(t/a\), and
all points on the right of \eqref{eq:G1} for these centers have tags
at most \(\Lambda t/a\) and lie within \((2\Lambda+5)t/a\) of \(x_z\).
Apply \eqref{eq:G1} to a common plane \(V\), multiply by the respective
masses, sum, and take the infimum. The construction supplies a separate
atom for every occurrence of a point, including repetitions.

When \(\rho_z>t\) the left side of \eqref{eq:G2} vanishes. Otherwise
\(|z-x_z|\le t/a\), and \(x_z\) carries an atom of weight at least
\(\rho_z^k\) in \(\nu_{D_0t}\). Summing \eqref{eq:G2} and using
\(\beta_\sigma(z,r)^2\le2^{k+2}\beta_\sigma(z,t)^2\) for \(t/2<r\le t\),
we obtain for every dyadic \(T\)
\begin{equation}\label{eq:G3}
 \int_{B_T(q)}\int_0^T\beta_\sigma(z,r)^2\,\frac{dr}{r}\,d\sigma(z)
 \le C_1 E(q,D_0T).
\end{equation}

If all radii are at most \(T\) and the left side of \eqref{eq:G3} is
at most \(T^k\), then \(\sigma(B_T(q))\le C_d T^k\). To deduce this
from \cite[Theorem~9.2]{ENV}, restrict \(\sigma\) to centers in
\(B_T(q)\), which can only decrease the Jones numbers. Push the
restriction forward by \(z\mapsto(z-q)/T\) and multiply by \(T^{-k}\).
The resulting disjoint packing measure on \(B_1\) has integrated square
function at most one. By Chebyshev's inequality the set where
\(\int_0^1\beta(z,r)^2\,dr/r>1\) has measure at most one. The cited
theorem with zero Jones cutoff and \(M=\Gamma=1\) gives a dimensional
mass bound. Rescaling proves the assertion.

\subsection{The upper mass bound}

\begin{proof}[Proof of Lemma~\ref{lem:geometric}\textup{(iii)}]
Assume the mass bound through \(R/2\). For \(t\le R/4\), assign each
point of the support of \(\nu_t\) to a nearest point of \(X_t\).
Each fiber has mass at most \(At^k\), and the \(t\)-ball about each
of its points lies in the \(10t\)-ball about its net point. The fibers
meeting \(B_{R/4}(y)\) have net points in \(B_{R/2}(y)\), whence
\[
 E(y,R/4)\le A\widehat E(y,R/2).
\]
Set \(T=R/(4D_0)\). Under either energy hypothesis, \eqref{eq:G3} is
bounded by \(T^k\) provided \(C_1(1+A)\eta\le(4D_0)^{-k}\).

Cover \(B_{3R}(y)\) by \(C_{d,D_0}\) balls of radius \(T\). Apply the
preceding disjoint packing bound for each color, using only scales
\(s\le T\). For original atoms in \(B_R(y)\) the centers themselves
are covered. For direct atoms of spanning nodes there, the auxiliary
points lie in \(B_{2R}(y)\). If an additional atom lies in \(B_R(y)\)
and has tag \(\Lambda s\le R\), its node center belongs to \(B_{2R}(y)\)
and its auxiliary point to \(B_{3R}(y)\). Each spanning node contributes
at most \((k+1)a^{-k}\) times the auxiliary mass. Thus the original and
spanning atoms at these scales contribute at most \(C_2R^k\), with
\(C_2\) independent of \(A\). The finitely many scale bands between \(T\)
and \(R\) satisfy the same estimate by the separation bound in the
construction. Including the thin nodes gives
\[
 \nu_R(B_R(y))\le(C_3+A/4)R^k
\]
with \(C_3\) independent of \(A\). Fix \(A\ge2C_3+1\) and then choose
\(\eta\) as above. This proves the inductive step. The initial bound
holds below the smallest original radius.
\end{proof}

The induction hypothesis through \(R/2\) also controls
larger balls before the step at \(R\). For \(H\ge R\), cover \(B_H(y)\)
by \(O_d((H/R)^d)\) balls of radius \(R/2\) to estimate the atoms with
tags at most \(R/2\). The tags in a dyadic band \((h/2,h]\) above \(R/2\)
contribute at most \(C_{d,k,b}(H/h)^d h^k\) for \(h\le2H\), by the
construction and the fact that \(\Lambda\) is fixed. Summing gives
\[
 \nu_H(B_H(y))+\mathcal B(y,H)
 \le C_{d,k,b}(1+A)(H/R)^{d-k}H^k .
\]

\section{Square summability of deviations from planes}

We return to the setting of \eqref{eq:P}, with \(d\ge3\), \(k=d-2\)
and \(R_*=1\). Choose the dimensional constant \(b\) sufficiently small
for the simplices below and for the estimate away from the centers in
the next section. Fix the resulting constants in
Lemma~\ref{lem:geometric}. Corollary~\ref{cor:unilateral} supplies
the fitting planes for any prescribed sufficiently small \(\epsilon\)
once the parameters in \eqref{eq:P} are chosen accordingly.

\begin{proposition}[Packing of centers]\label{prop:packing}
There are dimensional constants \(\delta,\delta_*,r_*>0\) and
\(N_*,C_d<\infty\) with the following property. Suppose that the disjoint
balls \(B_{r_i}(p_i)\) satisfy the hypotheses of \eqref{eq:P}, with
\(\operatorname{diam}S\le r_*\), \(L\le\delta_* N^{-40}\) and \(N\ge N_*\).
Then the measures of Lemma~\ref{lem:geometric} satisfy
\(\nu_s(B_s(y))\le A s^k\) for every dyadic \(s\le1\) and every \(y\).
In particular,
\begin{equation}\label{eq:E12}
 \sum_i r_i^k+\sum_{(x,s)\ \mathrm{bad}}s^k+
              \nu_1(\mathbb R^d)\le C_d .
\end{equation}
\end{proposition}

Put
\[
 \beta(x,s)^2=s^{-k-2}\inf_P\int_{B_{10s}(x)}
                \operatorname{dist}(p,P)^2\,d\nu_s(p).
\]
All scale sums in this section are dyadic. Fix \(Q\le1/2\) dyadic and
assume that \(\nu_t(B_t(y))\le A t^k\) for every dyadic \(t\le Q\) and
all \(y\). We shall prove, for a prescribed \(\zeta>0\),
\begin{equation}\label{eq:E1}
 \mathcal E_Q:=\sup_y\sum_{s\le Q}\sum_{x\in X_s\cap B_Q(y)}
                        s^k\beta(x,s)^2\le \zeta Q^k .
\end{equation}
The parameters in Proposition~\ref{prop:packing} will depend on \(\zeta\),
which will be fixed in terms of \(\eta\) in Lemma~\ref{lem:geometric}.
The sum is finite since the nets are empty below the smallest original radius.

For fixed \(s\le t\le Q\) and any ball \(B_t\), we have
\begin{equation}\label{eq:E2}
 \sum_{x\in X_s\cap B_t}s^k\le C t^k,\qquad
 \beta(x,s)^2\le C\epsilon^2 \quad(x\in X_s).
\end{equation}
For the first bound, apply Lemma~\ref{lem:geometric}\textup{(ii)} on
the balls \(B_{2s}(x)\). They have bounded overlap by separation, and
their union lies in a ball of radius \(3t\), covered by a bounded number
of \(t\)-balls. For the second bound use a fitting plane and cover
\(B_{10s}(x)\) by \(s\)-balls. The counting bound holds on any fixed
dilation of \(B_t\), with a changed constant. Constants below may depend
on \(d,A,b\) and the fixed choices indicated in the proof, independently
of \(N\).

\subsection{Sampling simplices on larger balls}

Fix a large dyadic \(U_0\) depending only on \(d\), a small dyadic
\(\omega>0\), and then a dyadic \(D\gg U_0\). For each node \((x,s)\) put
\[
 s_j=D^j s,\qquad t_j=U_0s_j,\qquad j=0,1,\ldots .
\]
If \(t_j\le Q\), choose a nearest \(x_j\in X_{t_j}\) to \(x\), so that
\(|x_j-x|\le bt_j/10\). Stage \(j\) is \emph{unavailable} if \(t_j>Q\),
if \((x_j,t_j)\) is bad, or if some
\(p\in S_{t_j}\cap B_{3t_j}(x_j)\) has \(r_p>\omega t_j\).
Stop at the first unavailable stage.

For each fixed \(j\), the total weight \(s^k\) of nodes with
\(x\in B_Q(y)\), \(s\le Q\), at which stage \(j\) is unavailable is at most
\[
 C(1+j\log D)Q^k .
\]
Indeed, for \(t_j\le Q\) a single bad node or a single original ball
with \(\omega t_j<r_p\le t_j\) accounts for at most \(Ct_j^k\) by
\eqref{eq:E2}. All their centers lie in \(B_{6Q}(y)\). The corresponding
direct and original atoms have tags at most \(Q\), and every original
radius occurs for at most \(C_\omega\) choices of \(t_j\). Covering by
\(Q\)-balls gives a bound \(CQ^k\) independent of \(D\). For \(t_j>Q\)
there are at most \(C(1+j\log D)\) scales \(s\le Q\), and \eqref{eq:E2}
applies at each.

At an available stage place a regular \(k\)-simplex of circumradius
\(t_j/2\) in \(P_{x_j,t_j}\) about the projection of \(x\). Each vertex
lies in \(B_{t_j}(x_j)\), so there is a center \(w\in S_{t_j}\) within
\(bt_j\) of it. Availability gives \(r_w\le\omega t_j\). For that vertex
sample a point with law
\[
 \frac{\nu_{\omega t_j}\big|_{B_{2\omega t_j}(w)}}
      {\nu_{\omega t_j}(B_{2\omega t_j}(w))}.
\]
The denominator is at least \(c(\omega t_j)^k\) by
Lemma~\ref{lem:geometric}\textup{(ii)}. Each law is thus bounded by
\(Ct_j^{-k}\nu_{t_j}\) restricted to \(B_{2t_j}(x_j)\).
Write \(q_{j,l}\), \(1\le l\le k+1\), for the sampled centers and \(P_j\)
for their affine span. Draw the samples independently through all
available stages before testing any radii.

For small \(b,\omega\) the sampled simplex is uniformly nondegenerate
at scale \(t_j\). Its convex hull contains the \(k\)-disk of radius
\(c_dt_j\) about \(\pi_{P_j}x\). Indeed, after rescaling, the projection
and barycentric coordinates vary continuously with the vertices and the
unperturbed coordinates of the center are all \(1/(k+1)\). Choose \(U_0\)
large enough that the projection of \(B_{10s}(x)\) onto \(P_0\) lies in
the corresponding disk with margin \(c_dt_0/2\). For large \(D\) the
projections of all earlier samples have the same margin at subsequent
stages. Every point of \(S_{t_j}\cap B_{2t_j}(x_j)\) lies within
\(C\epsilon t_j\) of \(P_j\). To see this, project the vertices onto
the fitting plane. At unit scale their edge matrix has a bounded inverse
on its range, so points in the projected ball have uniformly bounded
affine coordinates. Interpolating the vertex errors gives the assertion.

For \(p\in S_s\cap B_{10s}(x)\), let \(Y_j\) consist of \(p\) and all
samples through stage \(j\) whenever these stages are available. Put
\[
 a=\frac{\operatorname{dist}(p,P_0)}{s},\qquad
 e_j=\frac{1}{t_j}\max_{z\in Y_j}\operatorname{dist}(z,P_j).
\]
In particular \(a,e_j\le C\epsilon\), with \(U_0\) fixed.

\begin{lemma}[Mean square deviation of the samples]\label{lem:sample-errors}
For \(j\ge1\), uniformly in \(D,j\) and \(y\),
\begin{equation}\label{eq:E3}
 \sum_{\substack{s\le Q,\ x\in X_s\cap B_Q(y)\\
                   0,\ldots,j\ \mathrm{available}}}
       \int_{B_{10s}(x)}\mathbb E\, e_j^2\,d\nu_s(p)
        \le C D^{kj}\mathcal E_Q .
\end{equation}
\end{lemma}

\begin{proof}
Let \(V\) minimize the integral defining \(\beta(x_j,t_j)\). The same
affine interpolation gives
\[
 e_j^2\le C t_j^{-2}\sum_{z\in Y_j}\operatorname{dist}(z,V)^2 .
\]
If the distance of any current vertex to \(V\) exceeds a fixed small
fraction of \(t_j\), this follows directly from boundedness of \(e_j\).
All points of \(Y_j\) lie in \(B_{10t_j}(x_j)\). On this ball a sample
from stage \(i\le j\) has law bounded by \(Ct_i^{-k}\nu_{t_j}\), and the
measure \(s^{-k}\nu_s\) restricted to \(B_{10s}(x)\) has bounded mass
and is dominated by \(s^{-k}\nu_{t_j}\). Since
\(s^{-k}+\sum_{i=0}^j t_i^{-k}\le Cs^{-k}\), the contribution of one
node is at most
\[
 C t_j^k\beta(x_j,t_j)^2
 \le C s^kD^{kj}\beta(x_j,t_j)^2.
\]
For each \((x_j,t_j)\) the sum of \(s^k\) over its assigned nodes is at
most \(Ct_j^k\) by \eqref{eq:E2}. Summing and covering \(B_{2Q}(y)\)
by \(Q\)-balls proves \eqref{eq:E3}.
\end{proof}

\subsection{Transporting height differences}

Take \(K=D^{10(d+1)}\) and, for \(a>0\), set \(R_j=K^jH_0s/a\).
Use Corollary~\ref{cor:surround} with center \(p\) and vertices
\(q_{0,1},\ldots,q_{0,k+1}\). Its shape constants depend only on
\(U_0,d\). We take \(\epsilon\) small enough that \(a\le a_0\),
which is possible since \(a\le C\epsilon\). By Lemma~\ref{lem:angular},
for every sufficiently large \(H_0\) we may take \(\xi=c_4/H_0\) in
\eqref{eq:C7}, with \(c_4>0\) independent of \(H_0\).

Fix \(C_T>100e^{T+3}\). Test consecutive available stages starting at zero
as long as \(C_T R_j\le1\). For \(z\in Y_j\) write \(w_{z,j}\) for
\eqref{eq:C4} on \([R_j/C_T,C_TR_j]\), and put
\[
 \begin{aligned}
 W_j&=\max_{z\in Y_j} w_{z,j},\\
 W_j^*&=\max_{z\in Y_j}\left(
 N^{-1}\operatorname{osc}_{[R_j/(K C_T),C_T R_j]}\widehat F_z
              +C C_T L R_j N^{20}\right),\\
 A_j&=\max_{p',q'\in Y_j}\ \sup_{|t|\le T}
                |g_{p'}(R_j e^t)-g_{q'}(R_j e^t)|.
 \end{aligned}
\]
Take \(H_0\) sufficiently large relative to \(K C_T U_0\) so that
\(t_j\le R_j/(10 K C_T)\). Since \(r_z\le t_j\) for \(z\in Y_j\),
all these intervals are contained in the range of \eqref{eq:P}.
In particular \(W_j\le W_j^*\). The quantity \(W_{j+1}^*\) controls
the normalized oscillations for \(Y_{j+1}\) throughout the interval
\([R_j/C_T,C_T R_{j+1}]\).

\begin{lemma}[Comparison between successive scales]\label{lem:height-transport}
At each tested stage,
\begin{equation}\label{eq:E4}
 A_j\le C(t_j/R_j+W_j+1/N).
\end{equation}
For consecutive tested stages,
\begin{equation}\label{eq:E5}
 \begin{aligned}
 A_j\le{}&\frac{C\log K}{D}A_{j+1}\\
 &+ C\log K\left(
  W_{j+1}^*+\frac1N+
  \left(\frac{t_{j+1}}{R_{j+1}}\right)^2+
          \frac{t_{j+1}}{R_{j+1}}e_{j+1}\right).
 \end{aligned}
\end{equation}
The constants are independent of \(D,K,H_0\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:heights} in both directions at radius \(R_je^t\) to obtain
\eqref{eq:E4}. For \eqref{eq:E5} fix \(p'\in Y_j\) and apply
\eqref{eq:C5} at \(r=R_{j+1}\) and \(2R_{j+1}\), comparing \(p'\) to
each new vertex \(v_l=q_{j+1,l}\). We take \(T\ge\log 2\). Write
\(V=V_{p'}(r)\) and \(V_\parallel\) for its projection onto the direction
space of \(P_{j+1}\). Then
\[
 \begin{aligned}
 c t_{j+1}|V_\parallel|-C t_{j+1}e_{j+1}
 &\le \max_l V\cdot(v_l-p')\\
 &\le C r\left(A_{j+1}+(t_{j+1}/r)^2+W_{j+1}^*+1/N\right).
 \end{aligned}
\]
The lower bound follows from the disk about \(\pi_{P_{j+1}}p'\) in the
convex hull. The upper bound uses the uniform positive lower bound for
\(F_{v_l}(r)/N\). For \(q'\in Y_j\),
\[
 |V\cdot(q'-p')|\le C t_j |V_\parallel|+C t_{j+1} e_{j+1}.
\]
Since \(t_j/t_{j+1}=D^{-1}\), substitution into \eqref{eq:C5} in both
directions bounds the absolute height difference at each outer radius
by the right side of \eqref{eq:E5} divided by \(\log K\).

For \(z=p',q'\) the derivative of \(g_z\) with respect to log radius
differs from \(F_z(R_{j+1})/N\) by at most \(CW_{j+1}^*\) almost
everywhere on the intervening interval, by the frequency identities.
The secant slope between the two outer radii has the same error bound.
Thus the derivative of the difference of heights is bounded by its
absolute secant slope plus \(CW_{j+1}^*\). Integrating over a logarithmic
distance at most \(\log K+T\) gives \eqref{eq:E5}.
\end{proof}

Set
\[
 \ell=C_5\frac{\log K}{D},\qquad \alpha=\ell D/K,
\]
where \(C_5\) is large enough for \eqref{eq:E4}--\eqref{eq:E5} and
\(D\) is sufficiently large that \(\ell<1/16\). If \(m\ge0\) is the
last tested stage, iteration of \eqref{eq:E5} with \eqref{eq:E4} at
stage \(m\) gives
\begin{equation}\label{eq:E6}
 \begin{aligned}
 A_0\le C\bigg[&
 \frac{\log K}{N}
 + D\sum_{j=0}^m\ell^j W_j^*
 +(\log K)\frac{a^2}{H_0^2}\\
 &+\frac{a}{H_0}\left(D\sum_{j=1}^m\alpha^j e_j+\alpha^m\right)
 \bigg].
 \end{aligned}
\end{equation}
Indeed \(t_j/R_j=U_0(D/K)^j a/H_0\), and the coefficient of the linear
error at \(j\ge1\) contains
\(C\log K\,\ell^{j-1}(D/K)^j\le CD\alpha^j\). The constant outside
the brackets is independent of \(D,K,H_0\).

\begin{lemma}[Alternatives for the deviation]\label{lem:height-alternatives}
For \(H_0\) and then \(J\) sufficiently large, if \(Na^2\ge J\) and
stage zero is tested, the following alternatives are exhaustive.
\begin{equation}\label{eq:E7}
 \begin{array}{ll}
  \textup{(i)}& W_j^*\ge c_5\,\ell^{-j/2}a^2
                         \quad\text{for some }0\le j\le m,\\[2pt]
  \textup{(ii)}&a^2\le C_6 D^2\displaystyle\sum_{j=1}^m\alpha^j e_j^2,\\[2pt]
  \textup{(iii)}&a\le C_6\alpha^m .
 \end{array}
\end{equation}
Here \(c_5>0\) may depend on \(D,K,H_0\), whereas \(C_6\) is independent
of these three parameters.
\end{lemma}

\begin{proof}
First take \(H_0\) large enough that the third term of \eqref{eq:E6},
including its constant, is at most \(\xi a^2/8\). Next choose \(J\)
large enough for Lemma~\ref{lem:angular} and for the same bound on the
first term when \(Na^2\ge J\). If \textup{(i)} fails, then
\(\sum_j\ell^jW_j^*\le2c_5a^2\) and \(W_0\le c_5a^2\).
Choose \(c_5\) small enough that the second term is at most \(\xi a^2/8\)
and \(2W_0\le\xi a^2\). If \textup{(ii)} and \textup{(iii)} also fail,
Cauchy--Schwarz gives
\[
 D\sum_{j=1}^m\alpha^j e_j+\alpha^m
 \le \left(\sum_{j\ge1}\alpha^j\right)^{1/2}
          \frac{a}{\sqrt{C_6}}+\frac{a}{C_6}.
\]
Since \(\xi H_0=c_4\) is fixed, a sufficiently large \(C_6\) yields
\(A_0\le\xi a^2\). Together with the bound on \(W_0\) this gives the
incompatible inequalities \eqref{eq:C7} for \(p\) and the first simplex.
\end{proof}

\subsection{Summing the alternatives}

\begin{proof}[Proof of Proposition~\ref{prop:packing}]
Fix \(y\). At each node with stage zero available, take \(P_0\) as a
competitor for the infimum to obtain
\begin{equation}\label{eq:E8}
 s^k\beta(x,s)^2\le
   \int_{B_{10s}(x)}\mathbb E\,a^2\,d\nu_s(p).
\end{equation}
We sum over \(s\le Q\) and \(x\in X_s\cap B_Q(y)\). The contribution
of nodes at which stage zero is unavailable is at most
\(C\epsilon^2 Q^k\) by \eqref{eq:E2} and the count of unavailable stages.
Terms with \(a=0\) vanish.

\smallskip
\noindent\emph{Integration over sampled centers.}
For any nonnegative function \(Z_s\) on \(S\), the sum of the right
sides of \eqref{eq:E8} with \(a^2\) replaced by \(Z_s(p)\) is bounded by
\[
 C\sum_{s\le Q}\int_{B_{12Q}(y)} Z_s(z)\,d\nu_s(z).
\]
With \(Z_s(q_{i,l})\) in place of \(a^2\), summing over nodes available
through \(i\), the corresponding bound is
\begin{equation}\label{eq:E9}
 C\sum_{s:t_i\le Q}\int_{B_{12Q}(y)} Z_s(z)\,d\nu_{t_i}(z).
\end{equation}
The first inequality follows by bounded overlap. For the second, use
the sampling law and \(\nu_s(B_{10s}(x))\le Cs^k\). At a fixed \(z\)
the sum of \(s^k\) over contributing \(x\) at a given scale is at most
\(Ct_i^k\) by \eqref{eq:E2}. The constants are independent of \(i,D\).
On the right of both inequalities the measures are bounded by \(\nu_Q\),
of mass at most \(CQ^k\) in \(B_{12Q}(y)\). The radius tests depend on
the samples through \(a\). We remove their indicators from nonnegative
upper bounds before applying \eqref{eq:E9}, retaining only the geometric
availability of the relevant stages. Since all samples were drawn
before testing, their unconditional marginal laws apply.

\smallskip
\noindent\emph{The range \(Na^2<J\).}
Take \(r=\sqrt N s\). If \(8r>1\), the number of possible scales is at
most \(C(1+\log N)\). The contribution is therefore at most
\(C J(1+\log N)Q^k/N\) by \eqref{eq:E2}. Otherwise \(r/4\ge t_0\) once
\(N_*\) is large. Apply Lemma~\ref{lem:small} to
\(p,q_{0,1},\ldots,q_{0,k+1}\) with \(h=s\). The least singular value
of the edge matrix divided by \(s\) is at least \(ca\). Indeed, its
scaled \((k+1)\)-volume is bounded below by \(ca\) by the base simplex
estimate, and the other singular values are bounded above. Using
\eqref{eq:F3} and the comparable frequency bounds in \eqref{eq:P} gives
\begin{equation}\label{eq:E10}
 a^2\le C_J\sum_{z\in Y_0}
 \left(N^{-1}\operatorname{osc}_{[r/4,8r]}\widehat F_z
                         +C Lr N^{20}\right).
\end{equation}
If the absolute pinching hypothesis of Lemma~\ref{lem:small} fails,
one summand is at least \(c/N\) by the same frequency comparison,
which suffices since \(Na^2<J\). For each center the bracket, summed
over \(s\) for which \([r/4,8r]\subset[r_z,1]\), is at most
\(C(\delta+\delta_*)\). This follows from monotonicity of \(\widehat F_z\),
bounded overlap in log radius and the geometric series in \(r\). With
the bracket set to zero on all other scales, \eqref{eq:E9} and its
counterpart for \(p\) bound the sum by \(C_J(\delta+\delta_*)Q^k\).

\smallskip
\noindent\emph{Alternative \textup{(i)} of \eqref{eq:E7}.}
For dyadic \(r\le2\) put
\[
 \begin{aligned}
 I(z,r)&=[r_z,1]\cap[r/(2KC_T),2C_T r],\\
 W(z,r)&=N^{-1}\operatorname{osc}_{I(z,r)}\widehat F_z
                         +C C_T Lr N^{20},
 \end{aligned}
\]
with zero oscillation on an empty interval. As above,
\(\sum_{r\le2} W(z,r)\le C_K(\delta+\delta_*)\) for each center.
Define
\[
 Z_{s,j}(z)=\sum_{r\le2}\min\left\{
      (K^j s/r)^2,\ \ell^j (r/(K^j s))^2 W(z,r)^2\right\}.
\]
For a witness \(z\in Y_j\) to \textup{(i)}, round \(R_j\) up to a
dyadic \(r\). Then \(W(z,r)\ge c_5\ell^{-j/2}a^2\), and
\[
 \frac{a}{2H_0}\le \frac{K^j s}{r}\le\frac{a}{H_0}.
\]
Both terms in the minimum are at least a fixed multiple of \(a^2\),
so \(a^2\le C Z_{s,j}(z)\). For fixed \(r\) the two terms are geometric
in opposite directions in \(s\). Splitting the sum at
\((K^j s/r)^2=\ell^{j/2}W(z,r)\) when \(W(z,r)>0\), we find
\begin{equation}\label{eq:E11}
       \sum_s Z_{s,j}(z)\le C\ell^{j/2}\sum_{r\le2} W(z,r).
\end{equation}
Thus the dependence of the testing radius on \(a\) introduces no
additional factor in the scale sum. Applying \eqref{eq:E9} to all
possible witnesses in \(Y_j\), including the analogous estimate for \(p\),
gives the bound
\[
 C_{D,K,H_0}Q^k(\delta+\delta_*)\sum_{j\ge0}(j+1)\ell^{j/2}.
\]

\smallskip
\noindent\emph{Alternative \textup{(ii)}.}
By Lemma~\ref{lem:sample-errors} the total contribution is at most
\[
 C D^2\sum_{j\ge1}(\alpha D^k)^j\,\mathcal E_Q .
\]
Since \(K=D^{10(d+1)}\) and \(\alpha=C_5\log K/K\), this is at most
\(\mathcal E_Q/2\) for sufficiently large \(D\). The constant outside
the sum is independent of \(D\).

\smallskip
\noindent\emph{Stopping and alternative \textup{(iii)}.}
If \(C_T R_0>1\) then \(a\le C_T H_0s\). By \eqref{eq:E2} the
corresponding sum is at most
\[
 C Q^k\sum_{s\le1}\min\{\epsilon^2,C_{H_0}s^2\}=o_{\epsilon\to0}(Q^k).
\]
If \textup{(iii)} holds and stage \(m+1\) is unavailable, the count of
unavailable stages gives the bound
\[
 C Q^k\sum_{m\ge0}(1+(m+1)\log D)\min\{\epsilon^2,\alpha^{2m}\}.
\]
Again this is \(o_{\epsilon\to0}(Q^k)\). Otherwise \(C_T R_{m+1}>1\),
so \(a\le C_T H_0 K^{m+1}s\). By \eqref{eq:E2} the sum is then at most
\[
 C Q^k\sum_{m\ge0}\sum_{s\le1}
      \min\{\epsilon^2,\alpha^{2m},C_{H_0} K^{2(m+1)}s^2\}.
\]
For each \(m\), discarding \(\epsilon^2\) from the minimum and splitting
at \(s\asymp\alpha^m K^{-m-1}/H_0\) bounds the inner sum by
\(C_{K,H_0}(1+m)\alpha^{2m}\). Dominated convergence gives the required
smallness, uniformly in \(Q\).

\smallskip
\noindent\emph{Choice of parameters.}
Fix \(\zeta=\eta\) from Lemma~\ref{lem:geometric}. Choose \(D,K,H_0,J\)
in the order above. Next take \(\epsilon\) small for the stopping terms,
then \(\delta,\delta_*\) small, \(N_*\) large and \(r_*\) small, including
the requirements of unilateral flatness. These choices ensure that the
sum of all terms except \textup{(ii)} is at most \(\zeta Q^k/2\).
Taking the supremum over \(y\) and absorbing \(\mathcal E_Q/2\) proves
\eqref{eq:E1}. None of the choices depends on \(N,Q\) or the number
of centers.

With \(Q=R/2\), \eqref{eq:E1} implies the required bound on
\(\widehat E\) in Lemma~\ref{lem:geometric}\textup{(iii)}. Induction on
dyadic radii yields the stated upper mass bound. Since \(S\) lies in
a unit ball and \(\nu_1\) contains every original and direct atom,
the upper bound at scale one implies \eqref{eq:E12}.
Discarding atoms with tags greater than one leaves all lower mass bounds
for \(s\le1\) unchanged.
\end{proof}

\section{Frequency away from a simplex of centers}

Let \(k=d-2\ge1\). We use the symmetric matrix \(B\), the ellipsoids
\(E_p(r)=\{d_p<r\}\), and the heights and frequencies of \eqref{eq:F1}.
In particular, by \eqref{eq:F2},
\begin{equation}\label{eq:A1}
 \begin{gathered}
 \left|\frac{d}{d\log r}\log K_p(r)-F_p(r)\right|\le C Lr,\\
 \widehat F_p(r)=e^{C_*Lr}(F_p(r)+1)\quad\text{is nondecreasing}.
 \end{gathered}
\end{equation}
All geometric constants below are uniform for the ellipticity class
\(\tfrac12 I\le B\le2I\) of \eqref{eq:F6}.

\subsection{The two frequency ranges}

\begin{lemma}[Frequency away from the centers]\label{lem:offaxis}
Fix \(0<c_{\rm s}<1<C_{\rm s}\). There exist positive integers
\(a<M<b<D\), a threshold \(N_*\ge100\), and positive constants
\(\rho_0,\epsilon_0,c_0,C_0,C\), depending only on \(d,c_{\rm s},C_{\rm s}\),
with the following property. Given \(N\ge N_*\), \(0<\rho<\rho_0\), set
\[
 h=\begin{cases}
 \rho^a & N>\rho^{-M},\\
 \rho^b & N\le\rho^{-M}.
 \end{cases}
\]
Let \(R>0\), let \(z\) be a point and \(p_0,\ldots,p_{k+1}\) be centers
such that \(s_0=d_{p_0}(z)\in[c_{\rm s}R,C_{\rm s}R]\).
Assume the following two conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In the coordinates \(X=p_0+s_0 B(p_0)^{1/2}x\), denote the points
and the transformed matrix by the same symbols, so \(p_0=0\),
\(B(0)=I\), and \(|z|=1\). In these coordinates assume
\begin{equation}\label{eq:A2}
  |p_i|\le C_{\rm s}h,\qquad d_{p_i}(z)\ge 1-C_{\rm s}h^2
  \quad (1\le i\le k+1).
\end{equation}
The affine span of \(p_1,\dots,p_{k+1}\) is a \(k\)-plane \(v+V\),
where \(v\perp V\), \(|v|\le\epsilon_0h\), and
\[
 B_V(0,c_{\rm s}h)\subset\operatorname{conv}\{p_i-v:1\le i\le k+1\}.
\]
\item In the original coordinates \(LR\le\rho^D\).
With \(I_R=[c_0R,C_0Rh^{-2}]\) if \(N>\rho^{-M}\) and
\(I_R=[c_0R,C_0R]\) otherwise, assume
\begin{equation}\label{eq:A3}
 0.9N\le \widehat F_{p_i}(r)\le N\quad(r\in I_R),\qquad
 \operatorname{osc}_{I_R}\widehat F_{p_i}\le\rho^D N
 \quad(0\le i\le k+1).
\end{equation}
All ellipsoids in these hypotheses are compactly contained in the domain.
\end{enumerate}
If \(N\le\rho^{-M}\), then \(\nabla u(z)\ne0\). If \(N>\rho^{-M}\),
then in the original coordinates
\begin{equation}\label{eq:A4}
 \sup_{y\in B(z,\rho R)}\ \sup_{0<r\le\rho R}\widehat F_y(r)
       \le C\rho N .
\end{equation}
The same estimate holds with either occurrence of \(\rho R\) multiplied
by a fixed constant, upon adjusting \(C,\rho_0\).
\end{lemma}

We prove the lemma in the coordinates of (i). The orthogonal invariance
explained after \eqref{eq:F6} identifies \(F_p(r)\) with the original
frequency at radius \(s_0r\), and similarly for \(K_p(r)\) before rescaling
the solution. We keep the original correction \(e^{C_*Ls_0r}\).
The transformed Lipschitz and drift bounds are \(O(Ls_0)\). Subtract
\(u(0)\) and divide by \(K_0(1)\), retaining the notation \(u\).
Put
\[
 T=100,\qquad U(t,\theta)=u(e^t\theta),\qquad \tau=F_0(1).
\]
Choose \(c_0<c_{\rm s}e^{-(T+3)}\) and \(C_0>2C_{\rm s}e^{T+3}\).
These choices allow all radii used below, including the two enlarged
radii in the comparison of heights. Equations \eqref{eq:A1} and
\eqref{eq:A3} give \(0.8N\le\tau\le2N\) and
\begin{equation}\label{eq:A5}
 e^{-C\rho^D N}\le e^{-\tau t}K_0(e^t)\le e^{C\rho^D N}
 \qquad (|t|\le T+1).
\end{equation}
In particular,
\begin{equation}\label{eq:A6}
 e^{-\tau t}\bigl(|U|+|\nabla_{t,\theta}U|\bigr)
      \le C N^{C}e^{C\rho^D N}\qquad (|t|\le T).
\end{equation}
Indeed, take \(m=1/N\) and \(r=e^t/(1-m)\) in \eqref{eq:F4},
which we recall in the normalized coordinates,
\begin{equation}\label{eq:A7}
 \sup_{E_p((1-m)r)} (|u-u(p)|+mr|\nabla u|)
       \le C m^{-d/2} K_p(r) \qquad (0<m\le1/2).
\end{equation}

\subsection{An annular estimate}

Fix integers \(a\ge4\), \(m>\max\{2a+2,12\}\), \(M>m+12\),
\(b>4M+10\). We take \(D>4b+2\) and increase it as needed in the
last part of the proof. For a linear \(k\)-plane \(V\), use the coordinates
\[
 \theta=(y,\sqrt{1-|y|^2}(\cos s,\sin s)),\qquad
 y=\pi_V\theta,\quad s\in\mathbb R/(2\pi\mathbb Z)
\]
relative to \(V\oplus V^\perp\). Only points with \(|y|<1\) require
an azimuth \(s\). Write \(d_{\mathbb S^1}\) for distance on the unit circle.

\begin{lemma}[Annular estimate]\label{lem:annulargap}
Suppose \(N>\rho^{-M}\), \(h=\rho^a\). There exists \(\gamma>0\)
such that, for \(\eta\in\{1/20,\rho\}\) and \(l=\gamma\eta^2\), the bound
\begin{equation}\label{eq:A8}
 e^{-\tau t}(|U|+|\nabla_{t,\theta}U|)\le e^{-c h^2 N}
\end{equation}
cannot hold on both of the following sets for any \(s_*\),
\[
 \begin{aligned}
 &\{|t|\le T,\ |y|\ge l\},\\
 &\{|y|\le 2l,\ t^2+d_{\mathbb S^1}(s,s_*)^2\le\eta^2\}.
 \end{aligned}
\]
Here \(c>0\) is arbitrary and fixed, and \(\rho_0\) may depend on \(c\).
\end{lemma}

\begin{proof}
Rotate \(V^\perp\) so that \(s_*=0\).
On \(|t|<T,\ |y|<3l,\ t^2+d_{\mathbb S^1}(s,0)^2>\eta^2/16\), put
\[
 G(t,s)=t^2-4T\log |2\sinh((t+is)/2)|,\qquad
 \Psi(t,\theta)=G(t,s)+J\eta^{-2}|y|^2 .
\]
The logarithm is periodic in \(s\) and harmonic off its pole, so that
\(G_{tt}+G_{ss}=2\). Derivatives of \(G\) of orders \(1\le j\le3\)
are bounded by \(C\eta^{-j}\). We claim that, with \(J\) sufficiently
large and then \(\gamma\) sufficiently small,
\begin{equation}\label{eq:A9}
 \Psi_{tt}I+\nabla_\theta^2\Psi\ge I .
\end{equation}
For an angular unit tangent \(X\), let \(w=\pi_VX\), let \(q\) be its
component along the azimuthal unit vector, and put
\(\mu=(1-|y|^2)^{1/2}\). Its radial component in \(V^\perp\) is
\(-y\cdot w/\mu\). Along the unit-speed great circle tangent to \(X\),
\[
 s'=q/\mu,\qquad s''=2q(y\cdot w)/\mu^3,\qquad
 (|y|^2)''=2|w|^2-2|y|^2 .
\]
Since \(|(s')^2-1|\le C(|w|^2+|y|^2)\), the left side of
\eqref{eq:A9} evaluated on \(X\) is at least
\[
 2-C\eta^{-2}(|w|^2+|y|^2)-C\eta^{-1}|y||w|
       +2J\eta^{-2}(|w|^2-|y|^2).
\]
This proves the claim by \(|y|\le3\gamma\eta^2\).
We also have \(\|\Psi\|_{C^3}\le C\eta^{-3}\) and
\(|\Psi|\le C(1+|\log\eta|)\).
The bounds
\[
 e^{|t|/2}(1-e^{-|t|})\le |2\sinh((t+is)/2)|
         \le e^{|t|/2}(1+e^{-|t|})
\]
imply
\begin{equation}\label{eq:A10}
 \Psi\le -T^2/2\quad (T/2\le |t|<T),\qquad
 \Psi\ge -T^2/10\quad (|t|\le1).
\end{equation}

Take a smooth cutoff \(\chi\) equal to the product of three factors.
The first is supported in \(|t|<T\) and equals one for \(|t|\le T/2\).
The second equals one for \(|y|\le l\) and vanishes for \(|y|\ge2l\).
The third vanishes within distance \(\eta/3\) of the pole in the
\((t,s)\)-cylinder and equals one at distance at least \(\eta\).
All cutoff derivatives through order two are bounded by \(C\rho^{-C}\).
We apply Lemma~\ref{lem:cylinder} to \(\chi U\) with empty exceptional
set, \(\kappa=\rho^m\), and \(\Phi=-t+\kappa\Psi\).
On the fixed annulus the cylinder operator \(P\) satisfies \(PU=0\),
its leading matrix differs from \(I\) by at most \(C_T\rho^D\)
in \(W^{1,\infty}\), and its drift is bounded.
For the derivative bound \(C\eta^{-3}\) of the weight,
\eqref{eq:C2} follows from \(\kappa=o(\rho^{12})\),
\(\rho^D=o(\kappa)\), and \(\tau\kappa\rho^{12}\to\infty\).

Suppose \eqref{eq:A8} holds on both sets. By \eqref{eq:A5}, for each
\(|t|\le1\) the cutoff retains at least half of the squared spherical
norm of \(e^{-\tau t}U\), since the removed norm is at most
\(Ce^{-ch^2N}\) and the height weight is uniformly comparable to one.
Using \eqref{eq:A10} and \(\tau\le2N\), we obtain
\[
 \|e^{\tau\Phi}\chi U\|_2
 \ge c'\exp(-\kappa T^2N/5-C\rho^DN).
\]
On the radial transition use \eqref{eq:A6} and \eqref{eq:A10}.
On the other two transitions use \eqref{eq:A8}. Thus
\[
 \|e^{\tau\Phi}[P,\chi]U\|_2\le C N^C\rho^{-C}
 \left(e^{-\kappa T^2\tau/2+C\rho^D N}
       +e^{-c h^2N+C\kappa N(1+|\log\rho|)}\right).
\]
The right side is \(o(\|e^{\tau\Phi}\chi U\|_2)\), uniformly in
\(N>\rho^{-M}\). Indeed \(\tau\ge0.8N\),
\(\rho^D\ll\kappa\ll h^2/(1+|\log\rho|)\), and
\(\log N+|\log\rho|=o(\kappa N)\).
This contradicts \eqref{eq:C3}.
\end{proof}

\subsection{Large frequencies}

\begin{proof}[Proof of Lemma~\ref{lem:offaxis} for \(N>\rho^{-M}\)]
In this range \(h=\rho^a\). We first compare the heights at the centers.
Uniformly for \(|t|\le T+1\) and \(r=e^t\),
\begin{equation}\label{eq:A11}
 |\log K_{p_i}(r)-\log K_0(r)|\le C_T Nh^2 .
\end{equation}
To prove this, set \(H=\log(1/h)\). At either \(r'=r/h\) or \(r'=r/h^2\), the
ellipsoids centered at \(p_i\) and \(0\) of radius \(r'\) differ by relative
translation and linear distortion at most \(C_T h^2\), since \(|p_i|\le C_{\rm
s} h\) and \(\|B(p_i)-I\|\le C\rho^D h\). By \eqref{eq:A7},
\[
 K_{p_i}(r')\le C_T h^{-d} K_0((1+C_T h^2)r'),
\]
where the constant is increased to leave a margin \(h^2 r'\), and the
difference of the values subtracted at the two centers is included by
\eqref{eq:A7}. The same bound holds upon interchanging the centers. Formula
\eqref{eq:A1} now bounds each absolute log difference at the two large radii by
\(C_T(Nh^2+|\log h|)\). On \([t,t+2H]\) the derivative of each log height
differs from a constant by at most \(C_T\rho^D h^{-2}N\), by \eqref{eq:A1} and
\eqref{eq:A3}. For an affine function \(g\) one has \(g(t)=2g(t+H)-g(t+2H)\),
so the same extrapolation has error at most \(C_T H \rho^D h^{-2}N\) here.
Since \(M>2a+2\) and \(D>4a+2\), \eqref{eq:A11} follows. In particular the
estimate is independent of the difference between the two slopes.

There is a fixed \(K\) such that on the annulus \(|t|\le T\),
\begin{equation}\label{eq:A12}
 \max_{1\le i\le k+1}\theta\cdot p_i\ge Kh^2
 \quad\Longrightarrow\quad
 e^{-\tau t}(|U|+|\nabla_{t,\theta}U|)\le e^{-c h^2N}.
\end{equation}
Indeed, writing \(r=e^t\), the identity \(|r\theta-p_i|^2=r^2-2r\theta\cdot
p_i+|p_i|^2\) and the metric error show that \(d_{p_i}(r\theta)\le r-Kh^2/2\)
when \(K\) is sufficiently large. Use \eqref{eq:A7} at \(r-Kh^2/4\), then
\eqref{eq:A1} to compare this height to the one at \(r\), gaining \(\exp(-c_T K
h^2 N)\). By \eqref{eq:A11} and \eqref{eq:A5} the losses are at most \(\exp(C_T
Nh^2+C_T\rho^D N)\) times a fixed power of \(h^{-1}\). Also \(|u(p_i)-u(0)|\le
C K_0(r/2)\le C e^{-cN}K_0(r)\) by \eqref{eq:A7} and \eqref{eq:A1}. Choosing
\(K\) large and then \(\rho_0\) small proves \eqref{eq:A12}.

The simplex hypothesis implies that
\begin{equation}\label{eq:A13}
 \max_{1\le i\le k+1}\theta\cdot p_i\ \ge\ c_{\rm s} h|\pi_V\theta|+\theta\cdot v .
\end{equation}
We claim \(|v|\le 4K h^2\). Suppose otherwise. Apply Lemma~\ref{lem:annulargap}
with \(\eta=1/20\), choosing \(\epsilon_0<c_{\rm s}\gamma\eta^2/2\). For
\(|y|\ge l\), \eqref{eq:A13} gives the threshold of \eqref{eq:A12} by
\(|v|\le\epsilon_0 h\). For \(|y|\le2l\) and \(s\) within \(\eta\) of the
azimuth of \(v\), one has \(\theta\cdot v\ge |v|/2>Kh^2\). Then \eqref{eq:A12}
implies \eqref{eq:A8} on both sets of Lemma~\ref{lem:annulargap}, a
contradiction.

By \eqref{eq:A2} and the metric error, \(z\cdot p_i\le C h^2\). Formula
\eqref{eq:A13} with \(\theta=z\) yields \(|\pi_V z|\le C h\). Now take
\(\eta=\rho\). As \(a\ge4\) and \(|v|\le4Kh^2\), formula \eqref{eq:A12} applies
for all \(|y|\ge l=\gamma\rho^2\). We show that
\begin{equation}\label{eq:A14}
             \sup_{B(z,30\rho)}|\nabla u|\ge e^{-10\rho N}.
\end{equation}
Otherwise compare all points in this ball to \((1-20\rho)z\). Formula
\eqref{eq:A7} at \(1-19\rho\) and \eqref{eq:A1} give \(|u((1-20\rho)z)|\le
C\rho^{-C}e^{-14\rho N}\) for small \(\rho\). Under the negation of
\eqref{eq:A14}, integration along segments shows \(|u|\le e^{-8\rho N}\) in the
ball, after decreasing \(\rho_0\). For \(s_*\) the azimuth of \(z\), all points
with \(|y|\le 2l\) and \(t^2+d_{\mathbb S^1}(s,s_*)^2\le\rho^2\) belong to this
ball since \(|\pi_V z|\le C h\). Multiplication by \(e^{-\tau t}\le e^{2\rho
N}\) gives the second part of \eqref{eq:A8}, contradicting
Lemma~\ref{lem:annulargap}. This proves \eqref{eq:A14}.

Fix \(C'>0\). For all \(|p-z|\le C'\rho\), choose a common \(\Lambda>C'\) large
enough that \(B(z,30\rho)\subset E_p(\Lambda\rho/2)\). Applying \eqref{eq:A7}
at \(\Lambda\rho\) to \eqref{eq:A14} gives \(K_p(\Lambda\rho)\ge c\rho
e^{-10\rho N}\). Also \(K_p(2\Lambda\rho)\le C\rho^{-C} e^{C_\Lambda\rho N}\)
by inclusion in a ball about \(0\) of radius \(1+C_\Lambda\rho\), \eqref{eq:A7}
with relative margin \(\rho\), and \eqref{eq:A1}. Since \(|\log\rho|\le \rho
N\), integration of \eqref{eq:A1} on \([\Lambda\rho,2\Lambda\rho]\) and
monotonicity give \(\widehat F_p(\Lambda\rho)\le C_\Lambda\rho N\). Indeed the
increment of \(\log(rK_p(r))\) on this interval is bounded below by \(c\widehat
F_p(\Lambda\rho)-C\). Taking \(C'\) to account for the fixed distortion of the
coordinates and undoing the normalization proves \eqref{eq:A4}.
\end{proof}

\subsection{Smaller frequencies}

\begin{proof}[Proof of Lemma~\ref{lem:offaxis} for \(N\le\rho^{-M}\)]
Here \(h=\rho^b\) and \(\delta=\rho^D\). We write \(C N^{C}\) for polynomial
factors whose exponents are independent of \(b,D\).
We first show that for each \(p=p_i\), including \(0\), there is a polynomial
\(P_p\) such that in the common coordinates
\begin{equation}\label{eq:A15}
 \|u-u(p)-P_p(\cdot-p)\|_{C^1(\overline B_1)}
       \le C N^{C} \sqrt{\delta},
\end{equation}
where \(P_p\) is homogeneous of some integer degree \(n_p\in[N/2,2N]\) and
\(P_0\) is harmonic. It suffices to bound \(K_p(1)\) from above at the other
centers.

To prove \eqref{eq:A15}, work in \(B(p)\)-normalized coordinates \(w\). Let
\[
 f(w)=\frac{u(p+B(p)^{1/2}w)-u(p)}{K_p(1)}.
\]
The denominator satisfies \(K_p(1)\le C N^C\) by \eqref{eq:A7} about the origin
at \(1+2/N\), \(|p|\le C_{\rm s}h\ll 1/N\), and \eqref{eq:A1}. In these
coordinates the coefficient matrix \(B_p\) has \(\|B_p-I\|_{C^{0,1}(B_2)}\le
C\delta\). For \(1\le r\le 1+8/N\) the heights of \(f\) are bounded above and
below by fixed positive constants, by \eqref{eq:A1}. Its energy on
\(B_{1+8/N}\) is at most \(C N\) by \eqref{eq:F3}. Let \(g\) be the harmonic
function with the same trace as \(f\) on that ball. The equation for \(f-g\),
tested against \(f-g\), and the Poincar\'e inequality give
\[
 \|f-g\|_{W^{1,2}(B_{1+8/N})}\le C\delta\sqrt N .
\]
Interior \(C^{1,1/2}\) estimates for \(f\) give
\(\|f\|_{C^{1,1/2}(B_{1+7/N})}\le C N^C\), by covering with balls of radius
\(c/N\) and rescaling. Write
\[
 \Delta(f-g)=\operatorname{div}((I-B_p)\nabla f)-b_p\cdot\nabla f
\]
with \(\|b_p\|_\infty\le C\delta\). On balls of radius \(c/N\) in \(B_{1+7/N}\)
the vector field in the divergence has \(C^{0,1/2}\) norm at most
\(CN^C\delta\), and the scalar source has \(L^\infty\) norm at most
\(CN^C\delta\).
The interior divergence-form Schauder estimate, combined with the Poisson
\(W^{2,q}\) estimate for the scalar source with \(q>d\), gives
\[
 \|f-g\|_{C^1(B_{1+6/N})}\le C N^C\delta .
\]

For \(1+2/N\le r\le 1+5/N\), compare the harmonic frequency of \(g\), without
subtracting its center value, to that of \(f\). The energies differ by at most
\(C N^C\delta\) by the energy estimate and the coefficient bound, and
\eqref{eq:F3} absorbs the flux correction at the same cost. The heights differ
by at most the same quantity by the \(C^1\) estimate and are bounded below.
Thus the two frequencies differ by at most \(C N^C\delta\), and the oscillation
of the harmonic frequency on this interval is at most \(C N^C\delta\). Expand
\(g=\sum_{j\ge0} Q_j\) in homogeneous harmonic polynomials. Orthogonality gives
\[
 F_g=\sum_j j\alpha_j,\qquad
 \frac{dF_g}{d\log r}=2\sum_j(j-F_g)^2\alpha_j,\qquad
 \alpha_j=\frac{\int_{\partial B_r} Q_j^2}{\int_{\partial B_r}g^2}.
\]
Since the interval has logarithmic length comparable to \(N^{-1}\), at some
radius the variance is at most \(C N^C\delta\). For \(D\) large this is smaller
than \(1/16\), so the nearest integer \(n_p\) to the mean carries all but \(C
N^C\delta\) of the mass. Indeed every other integer has distance at least
\(1/2\) from the mean. The bounds on \(F_g\) put \(n_p\) in the required range.
At the selected radius this yields a spherical \(L^2\) bound
\(CN^C\sqrt\delta\) for \(g-Q_{n_p}\). The harmonic interior estimate with
margin \(1/(2N)\), followed by the \(C^1\) comparison and multiplication by
\(K_p(1)\), gives \eqref{eq:A15} on \(E_p(1+1/N)\), with
\[
 P_p(X)=K_p(1)Q_{n_p}\bigl(B(p)^{-1/2}X\bigr).
\]
The ellipsoid contains \(\overline B_1\) since \(h\ll 1/N\) and \(\|B(p)-I\|\le
C\delta h\). The inverse linear transformation preserves homogeneity and at
\(p=0\) preserves harmonicity as well.

Put \(P=P_0,\ n=n_0\). The \(L^2(\mathbb S^{d-1})\) norm of \(P\) is \(1+O(CN^C\sqrt\delta)\) by \eqref{eq:A15}, since the height weight differs from one by \(O(\delta)\). At \(|x|=1\), subtract the Euler homogeneity identities for the approximants at \(p\) and \(0\), using \eqref{eq:A15} for the values and derivatives. We obtain
\[
 p\cdot\nabla P(x)+(n_p-n)P(x)-n_p\bigl(u(p)-u(0)\bigr)
                  =O(CN^C\sqrt\delta).
\]
The three terms on the left have distinct spherical harmonic degrees
\(n-1,n,0\). It follows that \(\|p\cdot\nabla P\|_{L^2(\mathbb S^{d-1})}\le C
N^C\sqrt\delta\) for each neighbor. Differences of the \(p_i\) span \(V\)
quantitatively at scale \(h\), and \(v\) is a convex combination of the
\(p_i\). Thus
\begin{equation}\label{eq:A16}
 \|\nabla_V P\|_{C^1(\overline B_1)}
      +\|v\cdot\nabla P\|_{L^\infty(B_1)}
       \le E,\qquad E=C N^C h^{-1}\sqrt\delta .
\end{equation}
The polynomial bound for the \(C^1\) norm in terms of the spherical \(L^2\)
norm follows by homogeneity on \(B_{1+1/N}\) and the harmonic interior
estimates with margin \(1/(2N)\).

Let \(Q\) be the restriction of \(P\) to \(V^\perp\). By integrating the
tangential derivative along segments, \(|P(x)-Q(\pi_{V^\perp}x)|\le E\) in the
unit ball. Since \(P\) is harmonic, \(\|\Delta_2 Q\|_\infty\le C E\) there by
\eqref{eq:A16}. Write \(Q(r,s)=r^n q(s)\). Then \(\|q''+n^2q\|_\infty\le C E\)
and \(q\) is a trigonometric polynomial of degree at most \(n\). Every Fourier
coefficient apart from \(\pm n\) is bounded by \(CE\) by division by
\(n^2-j^2\). Hence \(Q\) is within \(C N^C E\) in \(C^1\) of
\(Q_*(r,s)=r^n(\alpha\cos(ns)+\beta\sin(ns))\) on the two-dimensional unit
disk. The coefficients satisfy \((\alpha^2+\beta^2)^{1/2}\ge c>0\), by the
surface norm of \(P\) and the uniform approximation. The same \(C^1\)
approximation holds for \(P\) by \(Q_*\circ\pi_{V^\perp}\) on the full ball
using the bound on mixed derivatives in \eqref{eq:A16}.

On the unit normal circle the supremum of \(|v\cdot\nabla Q_*|\) equals
\(n|v|(\alpha^2+\beta^2)^{1/2}\), since \(n\ge2\). By \eqref{eq:A16}, \(|v|\le
CN^C E\). All errors just used are bounded by \(C N^{C_1}h^{-1}\sqrt\delta\)
for a fixed \(C_1\) independent of \(D\). Increase \(D\) so that
\(D/2>3b+MC_1\). The errors are therefore \(o(h^2)\) uniformly for
\(N\le\rho^{-M}\). As in the large-frequency case, \eqref{eq:A2} and
\eqref{eq:A13} give \(|\pi_V z|\le C h\). Consequently
\[
 |\nabla Q_*(\pi_{V^\perp}z)|
    =n(\alpha^2+\beta^2)^{1/2}(1-|\pi_V z|^2)^{(n-1)/2}\ge c'n
\]
because \(Nh^2=o(1)\). The \(C^1\) approximations imply \(\nabla u(z)\ne0\).
\end{proof}

\section{Summation over Whitney balls}

In this section the parent scale is one. We state the hypotheses
in a form that isolates the consequences of Proposition~\ref{prop:packing}
used in the summation. Let \(k=d-2\ge1\) and let \(p_i,r_i\) be a
nonempty finite family of centers and positive radii. Assume that for
some \(N\ge N_*\) and fixed \(R_0>0\),
\begin{equation}\label{eq:S1}
 \sum_i r_i^k\le C,\qquad
 0.9N\le \widehat F_{p_i}(r)\le N
 \quad(r_i\le r\le R_0).
\end{equation}
At each dyadic scale \(s\le R_*\), let \(X_s\) be a \(b_0s/10\)-net
in \(S_s=\{p_i:r_i\le s\}\), with \(b_0>0\) a sufficiently small
dimensional constant. At each good node \((x,s)\) there is an affine
\(k\)-plane \(P\) with
\[
 \operatorname{dist}(x,P)\le b_0s,\qquad
 \sup_{y\in P\cap B_s(x)}\operatorname{dist}(y,S_s)\le b_0s .
\]
Assume \(\sum_{\rm bad}s^k\le C\). Finally let the masses of
\eqref{eq:E12} have weights \(w_\alpha>0\), locations
\(x_\alpha=p_{i(\alpha)}\), and tags \(m_\alpha\ge r_{i(\alpha)}\).
We use the bounds
\begin{equation}\label{eq:S2}
 \sum_\alpha w_\alpha\le C,\qquad
 \nu_s(B_{2s}(p_i))\ge c_\nu s^k\quad (p_i\in S_s),\qquad
 \nu_s=\sum_{m_\alpha\le s}w_\alpha\delta_{x_\alpha}.
\end{equation}
Only tags at most \(R_*\) are needed.

Let \(E\) be a set of critical points and put
\[
 D(z)=\min_i\{d_{p_i}(z)+r_i\},\qquad
 D_\ell=D(z_\ell),\qquad B_\ell=B(z_\ell,c_wD_\ell).
\]
Suppose the balls \(B_\ell\) cover \(E\), have bounded overlap, and
each meet \(E\). Assume their centers lie in a fixed bounded region
and \(0<D_\ell\le2\), as in the application. The function \(D\)
is \(\sqrt2\)-Lipschitz, so \(D_\ell/2\le D(z)\le2D_\ell\)
on \(B_\ell\) for \(0<c_w<1/100\).
Suppose further that for fixed \(0<q<1\) and \(\kappa>0\),
\begin{equation}\label{eq:S3}
 \widehat F_z(t)\le qN
 \quad(z\in E\cap B_\ell,\ 0<t\le\kappa D_\ell).
\end{equation}
All frequency intervals used in these hypotheses are assumed admissible,
and we work under the uniform coefficient bounds of \eqref{eq:F6}.

\begin{proposition}[Whitney summation]\label{prop:whitney}
Under these hypotheses, for each fixed \(H\ge1\) there is a cover of
\(E\) by nonempty subsets \(E_j'\subset E\cap B(q_j,R_j')\) such that
\(HR_j'\le1\) and
\[
 N_j'=\sup_{z\in E_j',\,0<t\le HR_j'}\widehat F_z(t)\le qN .
\]
For every sufficiently large \(p\),
\begin{equation}\label{eq:S4}
 \sum_j(R_j')^k\left(\frac{1+N_j'}{1+N}\right)^p\le\tfrac12 .
\end{equation}
The right side may be replaced by any prescribed positive constant.
The threshold for \(p\) depends only on that constant, \(d,H\), and
the fixed bounds in the hypotheses, uniformly in \(N\) and the family.
\end{proposition}

\subsection{Exceptional balls at a given tolerance}

Denote the exponent \(D\) of Lemma~\ref{lem:offaxis} by \(D_0\)
to distinguish it from the function \(D(z)\). We fix the shape
constants \(c_{\rm s},C_{\rm s}\) of that lemma dimensionally.
Indeed, under a linear map with singular values in \([1/3,3]\),
a regular \(k\)-simplex of circumradius one centered at zero has
inradius about zero at least \(1/(3k)\) in its span. By compactness,
after sufficiently small perturbations of the vertices the projection
of zero onto their affine span remains the center of an inscribed disk
of radius at least \(1/(6k)\). The distance of that affine span from
zero can be made less than any prescribed \(\epsilon_0>0\).
We can thus take \(c_{\rm s}<1/(6k)\), choose \(C_{\rm s}\) sufficiently
large, and then fix \(b_0\) small in terms of the resulting \(\epsilon_0\).

Fix \(0<\rho<\rho_0\) and choose \(h\) as in Lemma~\ref{lem:offaxis},
so \(\rho^b\le h\le\rho^a\). We will discard a family of balls with
\begin{equation}\label{eq:S5}
 \sum_{\ell\ {\rm exceptional}}D_\ell^k\le C\rho^{-Q},
\end{equation}
where \(Q\) is independent of \(N,\rho\). On every remaining ball
we will apply Lemma~\ref{lem:offaxis} at every \(z\in E\cap B_\ell\),
taking \(R=D(z)\).

For any point \(w\), any \(t>0\), and a fixed large \(C_1\), the number of
indices \(\ell\) with \(D_\ell\in[t,2t)\) and
\(|z_\ell-w|\le C_1D_\ell\) is bounded by a constant depending on
\(d,C_1,c_w\) and the overlap bound. Indeed, the corresponding balls
lie in \(B(w,2(C_1+c_w)t)\) and have volumes at least \(c t^d\).
We use this count in the following four exclusions.

\begin{enumerate}[label=\textup{(\roman*)}]
\item
  Discard balls with \(D_\ell>\rho^B\), where the integer \(B>D_0+2b+10\) is
  fixed. In a dyadic range \([t,2t)\) the global count is at most \(Ct^{-d}\)
  by bounded overlap in a fixed region. Since \(k-d=-2\), the sum of
  \(D_\ell^k\) over the discarded balls is at most \(C\rho^{-2B}\). Take
  \(\rho_0\) so small that the remaining scales satisfy \(LD(z)\le
  \rho^{D_0}\), \(32h D_\ell\le R_*\), and \(C_2 D_\ell h^{-2}\le R_0\) for the
  fixed large \(C_2\) below.
\item
  Let \(t_\ell\) be the smallest dyadic scale at least \(\xi h^2D_\ell\), where
  \(\xi>0\) is fixed and small. Discard the ball if any \(p_i\in
  B(z_\ell,C_1D_\ell)\) has \(t_\ell\le r_i\le C_1D_\ell\). Here \(C_1\) is
  sufficiently large to contain all the neighborhoods used below. For each
  center this can only happen when \(r_i/C_1\le D_\ell\le r_i/(\xi h^2)\).
  Summing the local count over dyadic ranges and using \(k>0\) bounds the
  contribution to \eqref{eq:S5} by \(Ch^{-2k}\sum_i r_i^k\le Ch^{-2k}\).
\item
  Let \(s_\ell\) be the smallest dyadic scale at least \(16hD_\ell\). Discard
  the ball if a bad \(x\in X_{s_\ell}\) lies in \(B(z_\ell,C_1D_\ell)\). For
  each such \((x,s)\) the relevant \(D_\ell\) are comparable to \(s/h\). Thus
  the contribution to \eqref{eq:S5} is at most \(Ch^{-k}\sum_{\rm bad}s^k\le
  Ch^{-k}\).
\item
  Fix \(0<c_2<c_0/2\), \(C_2>2C_0\), where \(c_0,C_0\) are from \eqref{eq:A3}.
  For \(m_\alpha\le t_\ell\) put
\[
 \begin{aligned}
   W_\ell(\alpha)&=
     \frac{\widehat F_{x_\alpha}(C_2D_\ell h^{-2})
         -\widehat F_{x_\alpha}(c_2D_\ell)}{N},\\
   I_\ell&=\sum_{\substack{m_\alpha\le t_\ell\\
             |x_\alpha-z_\ell|\le C_1D_\ell}}
                     w_\alpha W_\ell(\alpha).
 \end{aligned}
\]
  Since \(t_\ell<c_2D_\ell\), the full interval is available by \eqref{eq:S1}.
  Discard the ball if \(I_\ell\ge\tfrac12 c_\nu t_\ell^k\rho^{D_0}\). For each
  fixed tag, integrate against the nonnegative Stieltjes measure \(d\widehat
  F_{x_\alpha}/N\), of total mass at most one on its allowed interval. A radius
  \(r\) can contribute only for \(h^2r/C_2\le D_\ell\le r/c_2\) and
  \(|x_\alpha-z_\ell|\le C_1D_\ell\). There are at most \(C(1+|\log h|)\) such
  indices by the local count. Integrating and summing the tag weights gives
\[
                   \sum_\ell I_\ell\le C(1+|\log h|).
  \]
  Using \(t_\ell\ge\xi h^2D_\ell\), we bound this contribution to \eqref{eq:S5}
  by \(Ch^{-2k}\rho^{-D_0}(1+|\log h|)\).
\end{enumerate}

These bounds imply \eqref{eq:S5}, for example with \(Q=2B+D_0+2bk+3\).

\subsection{Choice of centers in a Whitney ball}

Fix a nonexceptional ball \(B_\ell\). At any \(z\in E\cap B_\ell\) take a
minimizer \(x=p_i\) for \(D(z)\). Since \(r_i\le D(z)\le2D_\ell\) and
\(|x-z_\ell|\le(2\sqrt2+c_w)D_\ell\), exclusion (ii) gives \(r_i<t_\ell\). Thus
\(x\in S_{s_\ell}\), and a net point \(w\in X_{s_\ell}\) lies within
\(b_0s_\ell/10\) of \(x\). By (iii) this node is good. In the \(k\)-plane
parallel to its fitting plane through \(x\), place a regular simplex centered
at \(x\) with circumradius \(hD(z)\). Since \(hD(z)\le s_\ell/8\), the
projections of its vertices lie in the available disk of the fitting plane.
Consequently there are \(q_1,\ldots,q_{k+1}\in S_{s_\ell}\) within \(C b_0
s_\ell\) of the respective vertices. Set \(q_0=x\). All these points and their
\(2t_\ell\)-neighborhoods lie in \(B(z_\ell,C_1D_\ell)\) by choosing \(C_1\)
large enough. By (ii), each \(q_i\) has radius below \(t_\ell\).

By \eqref{eq:S2} each \(B(q_i,2t_\ell)\) contains tags of scales at most
\(t_\ell\) of total weight at least \(c_\nu t_\ell^k\). As \(I_\ell<\tfrac12
c_\nu t_\ell^k\rho^{D_0}\), from each such ball we may choose a tag with
\(W_\ell(\alpha)\le\rho^{D_0}\). Call the selected centers
\(p_0',\dots,p_{k+1}'\) and their original radii \(r_j'\) for \(0\le j\le
k+1\). Then
\[
 |p_0'-x|\le2t_\ell,\qquad r_j'\le t_\ell,\qquad
 d_{p_j'}(z)\ge D(z)-t_\ell ,
\]
where the last inequality follows from the minimum defining \(D(z)\).
Set \(R=D(z)\). Since \(d_x(z)=R-r_i\), the Lipschitz bound for \(B\)
and uniform ellipticity give
\[
 s_0=d_{p_0'}(z)=R+O(t_\ell+Lt_\ell R)=R(1+O(\xi h^2)).
\]
Hence in the normalized coordinates about \(p_0'\) the distance
from each \(p_j'\) to \(z\), measured in its own metric, is at least
\(1-C\xi h^2\). Moreover \(p_j'\) for \(j\ge1\) lies within
\(Cb_0s_\ell+2t_\ell\) of its simplex vertex in the original coordinates.
After normalization and division by \(h\), the simplex is the image
of a regular unit simplex under \((R/s_0)B(p_0')^{-1/2}\), up to
errors \(O(b_0+\xi h)\) in its vertices. The singular values of this
map are in \([1/3,3]\). The shape observation above verifies all of
\eqref{eq:A2} and the affine span conditions for \(\xi,b_0\) sufficiently
small and then \(\rho_0\) sufficiently small.
The interval in (iv) contains the required interval at \(R=D(z)\)
since \(D_\ell/2\le R\le2D_\ell\). Equations \eqref{eq:S1} and
\(W_\ell(\alpha)\le\rho^{D_0}\) therefore imply \eqref{eq:A3} at
each selected center.

Since \(z\) is critical, Lemma~\ref{lem:offaxis} rules out \(N\le\rho^{-M}\) on
a nonexceptional ball. Thus \(N>\rho^{-M}\) and \eqref{eq:A4} yields, for every
\(z\in E\cap B_\ell\),
\begin{equation}\label{eq:S6}
       1+\sup_{0<t\le\rho D(z)}\widehat F_z(t)\le C_3\rho N .
\end{equation}
The additive one is absorbed since \(N>\rho^{-M}\) and \(M>1\).

\subsection{Summation by the first exceptional scale}

\begin{proof}[Proof of Proposition~\ref{prop:whitney}]
Fix \(\rho_*<\rho_0\) so small that \(C_3\rho_*\le\min\{q,1/4\}\). Use
\(\rho_j=2^{-j}\rho_*\) for \(j=0,1,\dots\). Assign each Whitney ball to the
first index at which it is exceptional. Such an index exists since eventually
\(N\le \rho_j^{-M}\), when a nonexceptional ball could contain no relevant
critical point. The exceptional families need not be nested.

For index zero, cover \(E\cap B_\ell\) by a bounded number of pieces contained
in balls of radius \(\min\{\kappa/(2H),1/(2H),c_w\}D_\ell\). By \eqref{eq:S3}
the cap on each is at most \(qN\), and hence \((1+N_i')/(1+N)\le(1+q)/2\). By
\eqref{eq:S5} the total contribution to \eqref{eq:S4} is at most
\(C\rho_*^{-Q}((1+q)/2)^p\).

For index \(j\ge1\), put \(\rho=\rho_{j-1}\). Cover \(E\cap B_\ell\) by pieces
contained in balls of radius \(c_3\rho D_\ell\), with \(0<c_3<1/(4H)\). A
maximal subset separated at this radius gives at most \(C\rho^{-d}\) balls by
volume comparison. Since \(B_\ell\) was nonexceptional at tolerance \(\rho\),
\eqref{eq:S6} gives \(1+N_i'\le C_3\rho N\) for every resulting piece \(E_i'\),
because \(Hc_3\rho D_\ell\le\rho D(z)\) for its points. Their contribution to
\eqref{eq:S4} is at most \(C D_\ell^k\,\rho^{-2}(C_3\rho)^p\).

Summation with \eqref{eq:S5} at \(\rho_j=\rho/2\) bounds the total by
\[
 C\rho_*^{-Q}\big((1+q)/2\big)^p+
 C 2^Q\sum_{j\ge1}\rho_{j-1}^{-Q-2}(C_3\rho_{j-1})^p .
\]
This tends to zero as \(p\to\infty\), by the geometric series for \(p>Q+2\).
Both choices of radius give \(HR_i'\le1\) since \(D_\ell\le2\), and all caps
are at most \(qN\). This proves \eqref{eq:S4}.
\end{proof}

\section{Induction on the frequency bound}\label{sec:induction}

For a bounded set \(E\), denote by \(n_t(E)\) the least number of
Euclidean balls of radius \(t\) that cover \(E\). Work in one coordinate
neighborhood satisfying \eqref{eq:F6}, and write \(N_{\rm top}\) for
the frequency bound there. We use the same \(C_*\) and coefficient
bound \(L\) throughout the neighborhood. Fix the parameters of
Proposition~\ref{prop:packing} with \(b=b_0\) as required in
Proposition~\ref{prop:whitney}, and put \(q=1-\delta>0.9\).

\begin{proposition}[Local covering estimate]\label{prop:cover}
There are dimensional constants \(H>1\), \(p_0<\infty\) and
\(C_{\rm ind}<\infty\) with the following property. Let
\(1\le N\le N_{\rm top}\), \(0<R\le1\), and let
\(E\subset\mathcal C\cap B_1\) satisfy
\begin{equation}\label{eq:I1}
 E\subset B_{R/H}(x_*),\qquad
 \sup_{x\in E,\ 0<s\le R}\widehat F_x(s)\le N .
\end{equation}
Then
\begin{equation}\label{eq:M1}
 n_t(E)\le C_{\rm ind}(1+N)^{p_0}(R/t)^k
 \qquad(0<t\le R).
\end{equation}
\end{proposition}

\begin{proof}
We may assume \(E\ne\varnothing\). Under \(x=x_*+Ry\), use \(RL\)
as coefficient bound. Then the corrected frequency at \(y,s\) is
exactly the former one at \(x,Rs\), and
\(RL\le\delta_*N_{\rm top}^{-40}\le\delta_*N^{-40}\).
The ellipticity bounds are unchanged. The domain required around each
point of \(E\) is available since \(R\le1\) and the original neighborhood
extends to \(B_{R_{\rm ext}}\). We may therefore prove each induction
step in coordinates with \(R=1\), rescaling the covering radius as well.
Choose \(H\) large enough that \(2/H\le r_*\) in
Proposition~\ref{prop:packing}. We impose one further dimensional lower
bound on \(H\) below.

\smallskip
\noindent\emph{Bounded frequencies.}
Fix \(N_*\) sufficiently large for the preceding estimates, with
\(qN_*>1\). Suppose \(N\le N_*\). We apply the tubular estimate of
Huang and Jiang \cite[Theorem~1.10]{HJ} at bounded doubling.
The leading coefficients satisfy the required Hölder condition, for
instance with exponent \(1/2\). The doubling hypothesis is uniform in
the center, whereas \eqref{eq:I1} only controls points of \(E\).
We verify it on a fixed neighborhood of \(E\).

Choose \(x_0\in E\) and normalize \(K_{x_0}(1)=1\). By \eqref{eq:F4},
\(\sup_{B_{1/4}(x_0)}|\nabla u|\le C_d\). Integration of \eqref{eq:F2}
gives \(K_{x_0}(1/32)\ge c(d,N_*)>0\), whence
\(\sup_{B_{1/8}(x_0)}|\nabla u|\ge c(d,N_*)\) by integration along
segments. Apply Lemma~\ref{lem:local} on \(B_{1/4}(x_0)\) after a fixed
rescaling. This bounds the frequency at every center in \(B_{1/8}(x_0)\)
up to a fixed radius \(r_1'>0\).

Choose \(\eta>0\) with \(2\eta<1/8\) and \(2\sqrt2\,\eta<r_1'\).
If \(B_{2s}(y)\subset B_{2\eta}(x_0)\), then
\begin{equation}\label{eq:doubling}
 \frac{1}{2^d}
 \frac{\int_{B_{2s}(y)}|u-u(y)|^2}
      {\int_{B_s(y)}|u-u(y)|^2}
 \le C\,\frac{K_y(2\sqrt2\,s)^2}{K_y(s/(2\sqrt2))^2}
 \le C(d,N_*).
\end{equation}
The left side is the ratio of integral averages. For the first inequality,
integrate in adapted coordinates over \(E_y(2\sqrt2\,s)\) for the
numerator and over the annulus of radii \(s/(2\sqrt2)\) and \(s/\sqrt2\)
for the denominator, using \eqref{eq:F2}. The second follows by integrating
the same identity under the uniform frequency bound.

After rescaling \(B_{2\eta}(x_0)\) to \(B_2\), the cited estimate bounds
the volume of the \(s\)-neighborhood of the critical set in the inner
ball by \(Cs^2\) for small \(s\). Take \(H>2/\eta\), so
\(E\subset B_\eta(x_0)\). A maximal \(t\)-separated subset of \(E\)
has disjoint \(t/2\)-balls in \(T_t(E)\). Volume comparison gives
\(n_t(E)\le Ct^{2-d}\) for small \(t\), and a fixed Euclidean cover
suffices for the remaining radii. This proves the base case.

\smallskip
\noindent\emph{Selection of stopping balls.}
Assume \(N>N_*\) and that \eqref{eq:M1} holds for all frequency bounds
up to \(qN\). Fix \(0<t<1\), the case \(t=1\) being immediate.
For each \(x\in E\) put
\[
 \tau_x=\inf\{s\in(0,1]:\widehat F_x(s)\ge qN\},\qquad
 \inf\varnothing=+\infty.
\]
If all \(\tau_x\) are infinite, use induction on \(E\) with bound \(qN\).
Otherwise assign \(r(x)=\max\{\tau_x,t\}\) to the points with
\(\tau_x<\infty\). By continuity and monotonicity, \eqref{eq:P} holds at
every such point on \([r(x),1]\), including when \(\tau_x=0\).

Choose disjoint balls \(B_{r_i}(p_i)\) from this family, processing
the dyadic radius classes \((2^{-j-1},2^{-j}]\) in increasing order
of size. In each class take a maximal disjoint family among the balls
disjoint from all previous choices. This is a finite selection since
the radii are bounded below by \(t\). Every \(x\) with finite \(\tau_x\)
has a selected ball satisfying
\begin{equation}\label{eq:I3}
 r_i\le2r(x),\qquad |x-p_i|\le r_i+r(x)\le3r(x).
\end{equation}
The order of selection ensures the first inequality. By
Proposition~\ref{prop:packing} we have \eqref{eq:S1} and \eqref{eq:S2}
with \(R_0=R_*=1\), together with the required bound on bad nodes.

The set \(E_0=\{x\in E:\tau_x\le t\}\) is covered by \(B_{4t}(p_i)\)
with \(t\le r_i\le2t\). Since \(\sum_i r_i^k\le C_d\), subdivision gives
\begin{equation}\label{eq:terminal}
 n_t(E_0)\le C_dt^{-k}.
\end{equation}

\smallskip
\noindent\emph{The remaining points.}
For \(E_1=E\setminus E_0\) use the function
\(D(z)=\min_i(d_{p_i}(z)+r_i)\). On \(E\) we have
\(t\le D(z)\le1+2\sqrt2/H\le2\). If \(z\in E_1\) and
\(\tau_z<\infty\), then \eqref{eq:I3} yields
\[
 D(z)\le(2+3\sqrt2)\tau_z .
\]
Fix \(0<c_w<1/100\). Choose a maximal disjoint family of balls of
radii \(c_wD(z)/5\) centered at points of \(E_1\). Write \(z_\ell\)
for their centers and \(D_\ell=D(z_\ell)\).
Since \(D\) is \(\sqrt2\)-Lipschitz, intersecting candidate balls
have radii within a factor two. Thus the balls
\(B_\ell=B_{c_wD_\ell}(z_\ell)\) cover \(E_1\). The same comparison
at a common point, together with disjointness of the smaller balls,
gives bounded overlap.

For \(z\in E_1\cap B_\ell\), we have \(D_\ell/2\le D(z)\le2D_\ell\).
Hence \(0<s\le D_\ell/32\) implies \(s<\tau_z\), also when
\(\tau_z=\infty\). This verifies \eqref{eq:S3} with \(\kappa=1/32\).
Choose \(p_0\) so large that the sum in \eqref{eq:S4} is at most
\(1/(2H^k)\). We also require \(p_0\ge(Q+d)/M\), where \(Q\) is from
\eqref{eq:S5} and \(M\) from Lemma~\ref{lem:offaxis}.

Take the pieces \(E_i'\) constructed in Proposition~\ref{prop:whitney}.
For \(HR_i'\ge t\) we may use induction with radius \(HR_i'\) and
frequency bound \(1\le N_i'\le qN\). In the original coordinates the
outer radius is \(RHR_i'\le R\), and the hypotheses are imposed only
on the corresponding subset of \(E\). Consequently
\begin{equation}\label{eq:contract}
 \begin{aligned}
 \sum_{HR_i'\ge t}n_t(E_i')
 &\le C_{\rm ind}H^k t^{-k}\sum_i (1+N_i')^{p_0}(R_i')^k\\
 &\le \tfrac12 C_{\rm ind}(1+N)^{p_0}t^{-k}.
 \end{aligned}
\end{equation}

\smallskip
\noindent\emph{Pieces smaller than the covering radius.}
Each piece with \(HR_i'<t\) requires at most one ball of radius \(t\).
We count them using the first exceptional index in the proof of
Proposition~\ref{prop:whitney}. Recall that \(D_\ell\ge t\) for
every Whitney ball. At index zero, each such ball contributes a bounded
number of pieces, so \eqref{eq:S5} bounds their total number by
\(C\rho_*^{-Q}t^{-k}\). At index \(j\ge1\), let
\(\rho=\rho_{j-1}\) and denote by \(\mathcal L_j\) the set of indices
\(\ell\) first exceptional at \(\rho_j=\rho/2\). There are at most
\(C\rho^{-d}\) pieces per ball. Their number at index \(j\) is thus at
most
\[
 C\rho^{-d}t^{-k}\sum_{\ell\in\mathcal L_j}D_\ell^k
 \le C 2^Q\rho^{-Q-d}t^{-k}.
\]
If \(\mathcal L_j\ne\varnothing\), the preceding test succeeded and
\(N>\rho^{-M}\) by Lemma~\ref{lem:offaxis}. Thus \(\rho>N^{-1/M}\).
Summing the geometric series gives
\begin{equation}\label{eq:smallpieces}
 \sum_{HR_i'<t} n_t(E_i')\le C\big(1+N^{(Q+d)/M}\big)t^{-k}.
\end{equation}
By our choice of \(p_0\), we can take \(C_{\rm ind}\) large enough
that \eqref{eq:terminal} and \eqref{eq:smallpieces} together cost at
most \(\tfrac12 C_{\rm ind}(1+N)^{p_0}t^{-k}\).
Adding \eqref{eq:contract} and undoing the dilation proves \eqref{eq:M1}.
Induction on the successive ranges \(N\le N_*q^{-j}\), \(j\ge0\),
completes the proof.
\end{proof}

\subsection{Return to the original coordinates}

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(d\ge3\)]
Use the maps \eqref{eq:patch} with \(N=N_{\rm top}=C(d,\lambda,L)\mathcal N\).
The images of \(B_{1/H}\) under at most \(C(d,\lambda)\varepsilon^{-d}\)
such maps cover \(B_1\), since each contains a ball of radius
\(\sqrt\lambda\,\varepsilon/H\) about its center.
For \(0<t\le\varepsilon\), apply Proposition~\ref{prop:cover} in each
coordinate neighborhood with \(R=1\) and covering radius
\(\sqrt\lambda\,t/\varepsilon\). The image of each covering ball is
contained in a ball of radius \(t\). Thus
\[
 \begin{aligned}
 n_t(\mathcal C\cap B_1)
 &\le C\varepsilon^{-d}(1+N)^{p_0}(\varepsilon/t)^k\\
 &\le C(d,\lambda,L)\mathcal N^{p_0+80}t^{-k},
 \end{aligned}
\]
since \(d-k=2\). For \(\varepsilon<t\le1\) the bound \(Ct^{-d}\)
suffices, as \(t^{-2}\le\varepsilon^{-2}\). Taking \(t\downarrow0\)
in the coverings proves \eqref{eq:measure}. Enlarging their radii to
\(2t\) gives \eqref{eq:tube}. Hence \(p=p_0+80\) suffices.
\end{proof}

\begin{corollary}[Frequency at one center]\label{cor:one}
Suppose \(E_x(2R)\) is compactly contained in the domain of the solution
and \(2LR\le c_*\) as in Lemma~\ref{lem:monotone}. Then
\[
 \mathcal H^{d-2}(\mathcal C\cap E_x(R))
 \le C(d,\lambda)R^{d-2}(1+\widehat F_x(2R))^{p(d)} .
\]
\end{corollary}

\begin{proof}
In the coordinates of \eqref{eq:F1}, the supremum of \(|\nabla v|\)
on \(B_{3R/2}\) is at most \(C K_x(2R)/R\) by \eqref{eq:F4}.
Its supremum on \(B_R\) is at least \(c K_x(R)/R\) by integration
from the center. Therefore \eqref{eq:F2} gives
\[
 1+\log\frac{\sup_{B_{3R/2}}|\nabla v|}{\sup_{B_R}|\nabla v|}
 \le C(1+\widehat F_x(2R)).
\]
Apply Theorem~\ref{thm:main} to \(v(R\,\cdot)\) and undo the linear
transformation. The proof used only \(\operatorname{Lip} B+\|b\|_\infty\)
in addition to ellipticity. After this rescaling the corresponding bound
is at most \(C_\lambda LR\), so the constant depends only on \(d,\lambda\).
\end{proof}

For symmetric \(A\) the drift vanishes and \(I=D\). In that case
the uncorrected frequency in \eqref{eq:F1} is the radius times the
Dirichlet energy divided by the weighted surface integral of \(v^2\).

\end{document}